\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Vanishing ideals in Arf affine spaces}
\author{GPT 6.3, Opus 5.5 and Lynx 2.2}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study the affine spaces obtained by dropping the $2$ normalization equations of the noncommutative Arf spheres. We prove that finite matrices recover every affine crossing ideal at the origin. The testing size grows at most polynomially in the degree, with one exception for which we compute the exact size and find exponential growth. In the $2$ extreme cases we also find the exact size when there are enough coordinates. We describe the vanishing ideals of projective cones and give a construction transferring local matrix tests to these geometries. For the spheres we prove a graph product embedding over every field. This settles the question of matrix separation for all positive forbidden distances and gives polynomial size tests over every field. Over the complex numbers we also determine what is seen near a scalar point and near its permutation multiples.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take a complex sphere with coordinates $x_1,\ldots,x_N$. In passing to noncommutative coordinates we have $2$ equations for the radius,
\[
 \sum_i x_i x_i^*=\sum_i x_i^*x_i=1 .
\]
There is considerable freedom in prescribing how the coordinates pass through one another. One can for instance impose
\[
 x_i x_j^* x_k=x_k x_j^* x_i
\]
without imposing commutativity. More generally one can specify the exchanges by a set of forbidden distances. This differs from the partial commutation relations of Speicher and Weber \cite{swe} and Wang \cite{wang}, which are prescribed between pairs of coordinates. Here they depend on the positions of the letters in a word. The resulting spheres, coming from the study of monomial relations in \cite{mon}, were investigated in \cite{spheres}. The sets of distances that occur are closely related to the semigroups arising from the work of Arf \cite{arf}.

We would like to do algebraic geometry with this choice of exchanges. The first question is where the equations should live. Even for a homogeneous equation there is a difference between studying its solutions on a sphere and studying its cone. The radius in the above formulas is given by $2$ sums, and before imposing the sphere relations there is no reason for either sum to be central, invertible or equal to the other. We will therefore start with all the exchanges and leave out both sums.

Here is the rule. Write $y_i=x_i^*$ and read a word as a walk on the integers, with $x_i$ going up and $y_i$ going down. Label a step by $i$ and call the lower end of its edge its height. In comparing $2$ words we match steps with the same height, direction and label. We allow $2$ matched steps to cross when the distance between their heights is outside a specified set $D\subset\mathbb N_0$. We assume that $S=D\cup\{0\}$ satisfies
\[
 a,b,c\in S,\quad a,b\geq c\ \Longrightarrow\ a+b-c\in S .
\]
We denote by $J_D$ the ideal generated by the differences of words admitting such a matching, and by $I_D$ the ideal obtained by adding the sphere equations. Thus we have an affine space $\mathbb C^N_{[D]}$ and a sphere inside it. All these affine spaces have the same scalar points $\mathbb C^N$.

There is a useful surprise already with $2$ coordinates. Consider the $2$ rules $D=\emptyset$ and $D=\{0\}$. In the first case all crossings are allowed. In the second we must preserve the order of the visits to each edge. On the spheres the finite matrix solutions coincide, in every size \cite{spheres}. In affine space consider the point
\[
 x_1=e_{12},\qquad x_2=e_{13}
\]
in size $3$. It satisfies the second rule, whereas the $2$ sides of the alternating triple above for $(i,j,k)=(1,1,2)$ are $e_{13}$ and $0$. We wish to understand how much of the affine ideal can be recovered in this way, and at what cost.

As in \cite{ideals}, for an ideal $I$ we let $I_u,I_b,I_{\rm mat}$ be the vanishing ideals obtained by using operators on invariant dense domains, bounded operators and finite matrices, respectively. All the complex tests use actual adjoints. To test through degree $d$ means to distinguish every polynomial of degree at most $d$ outside the ideal by at least one of the indicated points.

\begin{samepage}
\begin{introthm}
For every Arf affine space we have
\[
 J_D=(J_D)_u=(J_D)_b=(J_D)_{\rm mat}
\]
even using only matrix points arbitrarily close to the origin. If $D^+=D-\{0\}$ is nonempty and $m=\min D^+$, the least testing size $K_D(d)$ through degree $d$ is $O_D((d+1)^m)$. For $0\in D$ and $N\geq2$ we have $\lim_{d\to\infty}\log K_D(d)/\log d=m$. When $0\notin D$ we can replace $m$ in the upper bound by the difference between the first $2$ positive elements of $D$.
\end{introthm}
\end{samepage}

The matrix points arbitrarily close to zero even recover the order on the sets of distances. For $N\geq2$ we have
\[
 \mathbb C^N_{[E]}\subset\mathbb C^N_{[D]}\quad\Longleftrightarrow\quad E\subset D
\]
when testing on these points in all sizes. In particular every choice of $D$ gives a different affine geometry already in $2$ coordinates.

For $D=\{m,m+1,\ldots\}$ the size bound is linear for every $m$. For $D=\emptyset$ the least size is at most $d$, and for the free affine space $D=\mathbb N_0$ it is at most $[d/2]+1$. Both bounds are sharp when $N$ is large compared with $d$. The last case, $D=\{0\}$, leads to a different kind of representation theory. An irreducible point is either a cycle with scalar weights or a finite chain on which each edge has its own tensor factor. Keeping the order on many edges is costly.

\begin{samepage}
\begin{introthm}
For $N\geq2$ the exceptional affine space has
\[
 K_{\{0\}}(d)\asymp 2^{d/4}
\]
with absolute comparison constants. The exact size is independent of $N$, and is given by an explicit formula.
\end{introthm}
\end{samepage}

For example, the first $12$ answers are
\[
 1,\ 2,\ 3,\ 4,\ 6,\ 7,\ 9,\ 11,\ 13,\ 16,\ 20,\ 24 .
\]
Thus in one geometry keeping the order on a single edge already distinguishes the affine space from its normalized version, and keeping it on many edges accounts for the growth of the testing size.

We next put equations on our affine spaces. For $0\notin D$ we can lift a polynomial of bidegree $(r,r)$ in $z,\bar z$ to an alternating word polynomial starting with $x$. Indeed the choice of order within the $x$'s and within the $y$'s makes no difference. In particular we can start with a complex projective variety, take its ordinary cone and lift the squared moduli of its homogeneous equations.

\begin{samepage}
\begin{introthm}
Suppose $0\notin D$. For a cone given by bihomogeneous equations of equal positive degrees in $z,\bar z$, let $I$ be generated by $J_D$ and their alternating lifts. We have
\[
 I_u=I_b=I_{\rm mat}
\]
with the same matrix bounds as for the ambient space. Modulo $J_D$ the common ideal is spanned by walks with a block of visits to one edge labelled by a bihomogeneous element of the ordinary vanishing ideal of the cone. The visits in a block may be separated by steps at any distances allowed to cross that edge.
\end{introthm}
\end{samepage}

For instance the equation $z_1\bar z_2=0$ gives the union of $2$ coordinate hyperplanes. Even imposing both orders of the alternating lift and their adjoints can miss a polynomial of degree $4$ in the vanishing ideal. A second construction works with an additional unitary coordinate $t$. We impose the equations of a given algebra on $x_i t^*$ and apply the crossing rules to all the coordinates, including $t$. This allows us to transport the local results of \cite{ideals} to whole families of affine manifolds.

We can now return to the normalized problem. Write $B_D$ for the complex sphere algebra, with $y_i=x_i^*$. Over an arbitrary field $F$ we also use the split sphere algebra $B_D(F)$, given by the same presentation with independent letters $x_i,y_i$. The last question of \cite{spheres} asks whether all the linear combinations missed by finite matrices are accounted for by the relations when $D$ contains a positive distance. Distinguishing $2$ lists of monomial relations is only a first step here. The sphere sums can change the length of a walk and can introduce arbitrary new heights.

\begin{samepage}
\begin{introthm}
Let $N\geq2$. For any field $F$ and any $D$, the split sphere algebra satisfies
\[
 \bigcap_{k\geq1}\ \bigcap_{\pi:B_D(F)\to M_k(F)}\ker\pi
 =
 \begin{cases}
 0& (D\ne\{0\}),\\
 \ker(B_{\{0\}}(F)\to B_\emptyset(F))& (D=\{0\}).
 \end{cases}
\]
For the complex sphere algebra $B_D$ the same formula holds with finite dimensional $*$-representations, and bounded $*$-representations separate $B_D$ for every $D$.
\end{introthm}
\end{samepage}

The last assertion also answers a question from \cite{curves}. There the polynomial algebra inside the universal $C^*$-algebra was shown to be separated by finite matrices, for numerical Arf semigroups, and it was asked whether the algebra presented by the relations embeds in it. By contrast, the universal $C^*$-algebra itself is residually finite dimensional only in the simplest cases \cite{curves}.

The main algebraic result behind this answer is an embedding of $B_D$ into a skew Laurent algebra. At each height we put a copy of the free or the ordinary sphere algebra, according to the rule at distance zero. The copies commute at the allowed positive distances. The issue is whether imposing the sphere sums separately at every height creates hidden equations among walks. The distinction between polynomial separation and separation in the universal $C^*$-norm remains important.

Here too we can ask how large a matrix is needed. The preceding exceptional affine example makes it worth distinguishing existence from a polynomial estimate.

\begin{samepage}
\begin{introthm}
Let $N\geq2$ and let $m$ be the first positive forbidden distance. Membership in the sphere ideal can be tested through degree $d$ in size at most
\[
 O_D((d+1)^{m+1})
\]
over every infinite field and with an additional logarithmic factor over finite fields. Over $\mathbb C$ the bound holds with actual adjoints, even arbitrarily close to the families of poles described below.
\end{introthm}
\end{samepage}

Finally, local tests present a difficulty even for the simplest positive forbidden sets. At a nonzero scalar point we can lose all the noncommutativity in a whole neighborhood, uniformly in the matrix size. To state the result let $p=(p_i)$ be a scalar point and call $(p_iU)$, with $U$ a permutation matrix of arbitrary size, the permutation poles of $p$.

\begin{samepage}
\begin{introthm}
Let $p\ne0$ be a scalar point of an Arf affine space or its sphere. Near the scalar matrices $p_i1$ we recover the defining ideal when $1\in D$, and precisely the classical vanishing ideal when $1\notin D$. Near the permutation poles we recover the defining ideal for every $D\ne\{0\}$. For $D=\{0\}$ these poles give the defining ideal for $D=\emptyset$ in the corresponding geometry.
\end{introthm}
\end{samepage}

In particular the origin, the ordinary scalar points away from the origin and the permutation poles have $3$ different roles. For $D=\{0\}$ in at least $2$ coordinates, the affine tests at these $3$ places give $3$ distinct ideals.

The paper is organized as follows. Sections 1-3 introduce the affine spaces and the matrix tests. Sections 4-5 deal with the exceptional space and the exact testing size. Sections 6-8 concern graph products, projective cones and the unitary coordinate. Sections 9-11 establish the sphere embedding and the separation results. Section 12 deals with the local tests.

\section{Arf affine spaces}

The monomial spheres of \cite{mon} give us a family of affine geometries by keeping the monomial relations and freeing the radius. To compare these geometries we use the description by forbidden distances from \cite{spheres}. Put $\mathbb N=\{1,2,\ldots\}$ and $\mathbb N_0=\mathbb N\cup\{0\}$. Throughout the paper $D\subset\mathbb N_0$ is a set for which
\[
 S=D\cup\{0\},\qquad a,b,c\in S,\quad a,b\geq c\ \Longrightarrow\ a+b-c\in S .
\]
This is the Arf condition. In particular $S$ is additive, by taking $c=0$. We write $D^+=D-\{0\}$. The case of numerical semigroups is discussed by Rosales et al. in \cite{rosales}. Here we allow an arbitrary common divisor, and the decision whether to forbid $0$ is separate.

Consider $\mathcal P=\mathbb C\langle x_1,\ldots,x_N,y_1,\ldots,y_N\rangle$ with $y_i=x_i^*$. Read a word from left to right as a walk on $\mathbb Z$ starting at $0$. Use $x_i$ for a step up and $y_i$ for a step down, both labelled $i$. The height is the lower endpoint. For $x_i x_j y_k y_l$ the heights are $0,1,1,0$.

\begin{samepage}
\begin{defn}
A matching between $2$ words is a bijection of their steps preserving heights, directions and labels. It is allowed if any $2$ steps appearing in opposite orders have heights $h,k$ with $|h-k|\notin D$. We put
\[
 \mathcal P_D=\mathcal P/J_D,\qquad
 J_D=(w-w'\mid w,w'\text{ admit an allowed matching}).
\]
We call the space with this coordinate algebra the Arf affine space $\mathbb C^N_{[D]}$. Its sphere has algebra
\[
 B_D=\mathcal P_D\Big/\left(\sum_i x_i y_i-1,\ \sum_i y_i x_i-1\right).
\]
Over a field $F$ we use the same presentations with independent letters $x_i,y_i$, and refer to these as the split algebras $\mathcal P_D(F)$ and $B_D(F)$.
\end{defn}
\end{samepage}

Prepending a word translates both height lists by the same amount. Taking adjoints reverses both lists and translates them by minus the common final displacement. Thus the defining differences span $J_D$ linearly and this is a $*$-ideal. We can replace the $x_i$ by linear combinations of alternating words $x_{j_1}y_{j_2}\ldots x_{j_{2r+1}}$, using the adjoints for the $y_i$. Indeed each replacement stays on the original edge, so we can match the new steps in groups, also in the expansion of a sum.

For $D=\mathbb N_0$ the algebra is free. For $D=\mathbb N$ we can permute like signs in an alternating run, by the exchanges
\[
 x_i y_j x_k=x_k y_j x_i,\qquad y_i x_j y_k=y_k x_j y_i .
\]
These generate all the relations in this case, since a letter cannot move past a different height. Even for $D=\emptyset$ the space is noncommutative. For example $x_1 y_1$ and $y_1 x_1$ use different heights.

For a $*$-ideal $I\subset\mathcal P$ consider the chain from \cite{ideals}
\[
 I\subset I_u\subset I_b\subset I_{\rm mat}.
\]
The last $3$ ideals consist of the polynomials vanishing on all solutions on common invariant dense domains, on bounded operators, and on matrices of all finite sizes, respectively. We require the involution to be represented by adjoints, in the sense of scalar products on the domain in the first case. Our scalar products are linear on the left. The vanishing is an operator identity, as in the hard vanishing ideals of Cimpri\v c, Helton, McCullough and Nelson \cite{chmn}. For split algebras we ask separately about the intersection of the kernels of all representations into $M_k(F)$, with no adjoint requirement.

We recall the elementary word model. Take letters $a_{ih},b_{ih}$ at all integer heights $h$, allowing any $2$ letters whose heights have distance outside $D$ to commute. A trace is a word modulo these interchanges, in the sense of Cartier and Foata \cite{cf}, see also Diekert and Rozenberg \cite{dr}. Denote the algebra with basis these traces by $H$, and the translation $h\to h+1$ by $T$. In the complex case use $a_{ih}^*=b_{ih}$.

\begin{samepage}
\begin{prop}\label{affembed}
There is an embedding into a skew Laurent algebra
\[
 \mathcal P_D\longrightarrow H[t,t^{-1}]_T,\qquad
 x_i\to a_{i0}t,\qquad y_i\to t^{-1}b_{i0},
\]
where $tut^{-1}=T(u)$. In the complex case $t$ is unitary.
\end{prop}
\end{samepage}
\begin{proof}
Moving all powers of $t$ to the right records the site letter of each step at its height, followed by the power given by the final displacement. Any $2$ lists give the same trace precisely when they admit an allowed matching. Indeed interchanges give such a matching by tracking the occurrences. Conversely bring the first desired occurrence to the front, crossing only letters inverted by the matching, and continue. The intermediate lists need not be walks. The independence of the traces now gives the assertion.
\end{proof}

We will also use a finite line of vertices. For each edge $h$ take operators $A_{ih}$ on a common space satisfying the indicated commutations with each other and with adjoints. Put $A_{ih}$ in block row $h$, column $h+1$ of $x_i$, with all other blocks zero, and set $y_i=x_i^*$. This gives a point of the affine space. From a given initial vertex matched walks visit the same edges, so either both are cut off by the boundary or the trace calculation applies. We call this the line model.

The next construction from \cite{spheres} will be needed in $2$ forms. We give the details to keep track of the labels in the second application.

\begin{samepage}
\begin{lem}\label{walk}
Let $h<k$ with $k-h\notin D$. Color the component of $h$ in the graph on $[h,k]$ joining heights at distances in $D^+$ blue, and the rest red. Then $k$ is red. There are $2$ closed walks with a common base, using these heights, with identical subsequences of directed steps of each color. Each extreme edge is visited once in each direction and the $2$ extreme trips occur in opposite orders.
\end{lem}
\end{samepage}
\begin{proof}
If the endpoints were connected, use a shortest path. Consecutive jumps have opposite signs by additivity, since $2$ jumps of the same sign could be replaced by their sum, which stays inside $[h,k]$. There cannot be just $2$ jumps, since we travel between the extremes of the interval. With at least $3$, a shortest jump can be taken in the interior. Indeed the first jump starts at the lowest point $h$ and the last one ends at the highest point $k$, so each of them is at least as long as its neighbor. With absolute lengths $a,c,b$ around this jump, the $3$ jumps can be replaced by one of length $a+b-c$ by the Arf condition. A path of length one is excluded by hypothesis.

Compress each run of edges of one color to a single edge. There are $2l$ edges, alternating in color. From the midpoint make successive straight trips out and back, of lengths
\[
 d_j=\min(j,2l+1-j),\qquad 1\leq j\leq 2l .
\]
Alternate the sides, starting on the right in one walk and on the left in the other. For the color just to the right of the midpoint, trip $j$ in the first walk agrees after restriction with trip $j+1$ in the second. Indeed they go to the same side, the possible extra edge has the other color, and the unmatched trips disappear. For the other color interchange the walks. Expanding the runs proves the assertion. Matching in order on each color is allowed, since inversions occur only between colors.
\end{proof}

Here is the case $l=3$, with the runs already compressed. The edges of the first color are drawn in blue and the others in magenta. The trips of the first walk are drawn above the line and those of the second walk below it, in the order in which they are made, going away from the line.
\[
\begin{tikzpicture}[scale=1.25]
\foreach \i/\c in {0/blue,1/magenta,2/blue,3/magenta,4/blue,5/magenta}{\draw[very thick,\c] (\i,0)--(\i+1,0);}
\foreach \i in {0,...,6}{\fill (\i,0) circle (1.6pt);}
\draw (3,0) circle (3.5pt);
\foreach \k/\l in {1/1,2/-2,3/3,4/-3,5/2,6/-1}{\draw[<->,thin] (3,0.32*\k) -- (3+\l,0.32*\k);}
\foreach \k/\l in {1/-1,2/2,3/-3,4/3,5/-2,6/1}{\draw[<->,thin] (3,-0.32*\k) -- (3+\l,-0.32*\k);}
\end{tikzpicture}
\]
Only the $2$ middle trips reach the extreme edges, and they do so in opposite orders in the $2$ walks.

In particular suppose one coordinate is a unitary $t$. On the upward steps at the extremes put $ut,vt$, assumed to be alternating substitutions, and on the remaining steps put $t$ or $t^*$. Reading the resulting relation and conjugating by a power of $t$ gives
\[
 [u,t^{k-h}v t^{h-k}]=0 .
\]
When $0\notin D$ the analogous formula $[u,v]=0$ follows from the exchange on $3$ alternating steps. We will also use the construction with many labels left free.

\section{Finite matrix tests}

We use the line model to separate linear combinations of traces. The issue is to impose all the required commutations, including those with adjoints, while retaining one chosen coefficient.

Call distinct heights independent if their distance is outside $D$. Group together letters at the same height when $0\notin D$, bringing them together across independent heights as long as possible. Each resulting syllable is a commutative monomial at one height. When $0\in D$ we take individual letters as syllables.

For a list of syllables order each earlier occurrence before each later one whenever their heights are equal or fail to be independent, and take the transitive closure. The linear extensions of this order differ by interchanges at independent heights. Indeed the first occurrence of any extension can be brought to the front by such interchanges, and we can continue. For $0\notin D$ the list is reduced in the following sense. Between consecutive occurrences of the same height we have an occurrence at a distinct dependent height, lying between them also in the order.

\begin{samepage}
\begin{lem}\label{afedges}
Take as vertices the order ideals $I$ of this finite poset, and draw an edge from $I$ to $I\cup\{s\}$ whenever both are vertices and $s\notin I$. Write $E_s$ for the matrix with entry $1$ on these directed edges and zero elsewhere. For independent heights the matrices $E_s,E_t$ commute with each other and with each other's adjoints.
\end{lem}
\end{samepage}
\begin{proof}
Adding $s$ requires $s$ absent and all its immediate predecessors present. Removing it requires $s$ present and all its immediate successors absent. Any $2$ occurrences at independent heights cannot be related by a cover, so changing one never affects the eligibility of the other. The claim follows for either orientation of each edge.
\end{proof}

Denote by $K_D(d)$ the least size testing membership in $J_D$ through degree $d$ on matrix points with adjoints. We can always pad by zero blocks.

\begin{samepage}
\begin{thm}\label{afmatrix}
The matrix vanishing ideal of the affine space is $J_D$, even using arbitrarily small points. For $m=\min D^+$ finite we have
\[
 K_D(d)\leq
 \begin{cases}
 (1+d/m)^m& (0\in D),\\
 4m(1+d/m)^m& (0\notin D).
 \end{cases}
\]
For $D=\emptyset$ we have $K_D(d)\leq d+1$, and for $D=\{0\}$ we have $K_D(d)\leq2^d$.
\end{thm}
\end{samepage}
\begin{proof}
Collect equal traces in the polynomial, and choose a surviving term with a maximal number $r$ of syllables. We may suppose $r>0$. Use the interval of vertices visited by this walk, of length at most $d$. Take a copy of the space in Lemma~\ref{afedges} at each vertex. Write $A_{ih}$ for the block of $x_i$ from row $h$ to column $h+1$, with $A_{ih}^*$ the reverse block of $y_i$. We test the entry from the empty ideal at $0$ to the full ideal at the endpoint of the chosen walk, reading products from row to column.

If $0\in D$, put in $A_{ih}$ the sum of $E_s$ over the occurrences of $x_i$ at height $h$ and of $E_s^*$ over those of $y_i$ there. Lemma~\ref{afedges} supplies all the required commutations. Each letter must add an occurrence in order to reach the full ideal. Thus only linear extensions of our trace can contribute, and its coefficient is multiplied by a positive integer. We can restrict to the reducing subspace of states $(I,h)$ with $h$ the sum of the signed steps in $I$, since each nonzero transition preserves this equality in both directions. This costs at most one dimension per ideal.

Suppose $0\notin D$. On each undirected edge for $s$ take the projection onto the sum of its $2$ basis vectors, and let $P_s$ be their orthogonal sum. Equivalently
\[
 P_s=(E_s+E_s^*+E_sE_s^*+E_s^*E_s)/2.
\]
At the same height distinct $P_s$ have orthogonal supports. Indeed one cannot remove an occurrence and add the next one at the same vertex, by the intervening dependent occurrence. Put
\[
 A_{ih}=\sum_{s:\,h_s=h}\lambda_{is} P_s
\]
with independent complex parameters. These are commuting normal matrices at each height and satisfy the other commutations by the lemma.

Each syllable now moves at most one edge, by orthogonality at its height. Hence the selected entry requires $r$ syllables, each adding an occurrence. In making this calculation we can first multiply the site coefficients in their grouped order, since independent heights commute. A contribution specifies a monomial in $\lambda_{is},\bar\lambda_{is}$, recording the letters at each occurrence, with multiplier $2^{-r}$. Equal monomials give equal traces by the linear extension description. The chosen trace contributes at least once, so generic parameters detect the polynomial. Here we use that the parameters and their conjugates are algebraically independent as polynomial functions of the real and imaginary parts. For $D=\emptyset$ it suffices to use scalar parameters on each edge of the line, since then the entire trace is a commutative monomial.

If $m$ exists, the occurrences in any residue class of heights modulo $m$ form a chain, since all positive multiples of $m$ belong to $D$. For chain lengths $n_j$ the number of ideals is at most
\[
 \prod_{j=1}^m(1+n_j)\leq(1+r/m)^m.
\]
In the projection construction delete isolated states. An edge at height $h$ uses only its $2$ ideals and the $2$ line vertices $h,h+1$, and each ideal has at most $m$ outgoing edges. This gives the factor $4m$. In the directed construction the crude bound of $2^r$ ideals also applies when $D=\{0\}$. Finally, scaling preserves the defining relations by homogeneity, and a nonzero polynomial entry at scale $1$ stays nonzero at arbitrarily small positive scales.
\end{proof}

In particular the small matrix points determine even the choice made at zero. This gives a simple order relation between our geometries, for which the corresponding statement about the spheres has exceptions.

\begin{samepage}
\begin{prop}\label{aforder}
For $N\geq2$, the inclusion of affine matrix points
\[
 \mathbb C^N_{[E]}\subset\mathbb C^N_{[D]}
\]
in all sizes holds exactly when $E\subset D$. It suffices to test the inclusion in any neighborhood of the origin.
\end{prop}
\end{samepage}
\begin{proof}
The reverse implication follows from the definition. For the forward one Theorem~\ref{afmatrix} gives $J_D\subset J_E$. If $0\in E-D$, the difference $x_1 y_1 x_2-x_2 y_1 x_1$ belongs to $J_D$ but its $2$ terms have different traces for $E$. For a positive distance $k\in E-D$, use Lemma~\ref{walk} on $[0,k]$ for $D$, giving all steps label $1$. The $2$ upward steps at the extreme edges are uniquely specified by their heights and signs, and must cross in any matching. Thus the difference belongs to $J_D$ and is nonzero modulo $J_E$, again a contradiction.
\end{proof}

We finish with the $2$ extreme cases. Here the bounds of Theorem~\ref{afmatrix} can be improved, and they become exact when there are enough coordinates. For $D=\emptyset$ all the site letters commute, and for $D=\mathbb N_0$ the algebra is free.

\begin{samepage}
\begin{thm}\label{extreme}
For $d\geq1$ we have $K_\emptyset(d)\leq d$, with equality when $N\geq d$. For the free affine space we have $K_{\mathbb N_0}(d)\leq[d/2]+1$, with equality when $d\leq 2N+1$.
\end{thm}
\end{samepage}
\begin{proof}
Consider first $D=\emptyset$. Here the balanced words commute modulo $J_\emptyset$, since moving a closed walk does not change any height. Let $B$ be the commutative $*$-algebra spanned by the balanced words at an irreducible matrix point. For atoms $p,q$ of $B$ we have $(px_iq)^*(px_iq)\in qBq=\mathbb Cq$, and likewise in the other order. Thus every nonzero block $px_iq$ is a scalar multiple of a unitary from $qH$ to $pH$. If $px_iq$ and $p'x_jq$ are nonzero with $p\neq p'$, then $p(x_iqy_j)p'\neq0$, which is impossible since $x_iqy_j\in B$. The same holds for the sources, so the atoms form disjoint paths and cycles. Also the blocks of the different $x_i$ between the same atoms are proportional, since $(px_iq)(px_jq)^*\in pBp$. Identify the spaces along a path by these unitaries, and along a cycle except at the last edge, where we diagonalize the remaining unitary. Irreducibility now leaves a family of weighted shifts with scalar weights, on a path or on a cycle of lines.

Now take a polynomial of degree at most $d$, nonzero modulo $J_\emptyset$. By scaling all the coordinates by a complex number, we can assume that all its traces have the same numbers $u,v$ of upward and downward steps. A trace is now just a multiset of site letters. Choose a surviving trace whose heights span the shortest interval, consisting of $r$ edges. Use the path on these edges with generic scalar weights, and the entry from the vertex $0$ to the vertex $u-v$. A trace contributes there exactly when its heights lie in this interval, and it contributes its own monomial in the weights. Thus the path of size $r+1$ detects the polynomial. If $r\leq d-1$ we are done. Otherwise every trace is a straight walk, with $u+v=d$ and $uv=0$. On a cycle of length $d$ the heights of such a walk are distinct modulo $d$, so the cycle with generic weights detects the polynomial. This proves $K_\emptyset(d)\leq d$.

For $N\geq d$ consider the standard polynomial
\[
 f=\sum_{\sigma\in S_d}{\rm sgn}(\sigma)\,x_{\sigma(1)}\ldots x_{\sigma(d)}.
\]
Its traces are distinct, so $f\notin J_\emptyset$. On a path with fewer than $d$ edges every term vanishes. On a cycle of length $n<d$, the term of $\sigma$ is the product of the weights of its labels at the positions $0,\ldots,d-1$, taken modulo $n$. It does not change when we exchange the labels at the positions $0$ and $n$, while the sign changes. Thus $f$ vanishes on all points of size less than $d$.

Consider now $D=\mathbb N_0$, where $\mathcal P_D$ is free. The substitution $x_l=h_l+ig_l$, $y_l=h_l-ig_l$ is an invertible linear change of variables. A polynomial vanishing on all $k\times k$ matrices thus gives a polynomial in the $h_l,g_l$ vanishing on all Hermitian matrices. Since the Hermitian matrices form a real form of $M_k(\mathbb C)$, this is a polynomial identity of $M_k(\mathbb C)$. Such identities have degree at least $2k$ by \cite{al}, and taking $k=[d/2]+1$ gives the upper bound. For the lower bound put $k=[d/2]\leq N$, and substitute $2k$ distinct letters among the $x_i,y_i$ into the standard polynomial of degree $2k$. The result is nonzero, and vanishes on $M_k(\mathbb C)$ by \cite{al}.
\end{proof}

\section{The second multiplicity}

When crossings at zero are allowed, grouping equal heights improves the exponent in the size bound. Put $S=D\cup\{0\}$ with $D^+\ne\emptyset$, and write
\[
 S'=D^+-m,\qquad m'=\min(S'-\{0\}).
\]
By the Arf rule $S'$ is additive. We have $m'\leq m$ since $2m\in D$. The following count explains the occurrence of $m'$.

For a set $A$ of heights let $p(A)$ be the largest number of pairs of distinct dependent heights in $A$ such that heights belonging to different pairs are independent. If the pairs are $(a,a+l)$ and $(b,b+k)$ with $a<b$, then $b-a\notin S'$. Indeed otherwise $b-a+k-m\in S'$, giving $b+k-a\in D$. Thus the lower endpoints lie in distinct residue classes modulo $m'$. Conversely the pairs $(j,j+m)$ for $0\leq j<m'$ work, since the cross distances are $t,m-t,m+t$ with $0<t<m'$. Hence $p(\mathbb Z)=m'$.

For instance $D=\{4,6,8,9,\ldots\}$ has $m=4$ and $m'=2$, so the exponent in the next result drops from $4$ to $2$. The program \texttt{ideals.py} counts the ideals of the syllable posets of sampled walks. For this set the largest count it finds with $n$ syllables is $n^2$ for $n$ even and $n^2-1$ for $n$ odd, reached by walks oscillating over short windows.

\begin{samepage}
\begin{thm}\label{afsecond}
For $0\notin D$ with $D^+\ne\emptyset$ we have
\[
 K_D(d)=O_D((d+1)^{m'}).
\]
In particular for $D=\{m,m+1,\ldots\}$ we have $K_D(d)\leq4m\,4^m(d+1)$.
\end{thm}
\end{samepage}
\begin{proof}
First suppose the positive gaps form a finite set $G$. In a reduced syllable poset on $n$ occurrences with height set $A$ and $p=p(A)$, we bound the number of ideals of any fixed cardinality by
\[
 O_D\big((n+1)^{\max(p-1,0)}\big).
\]
We argue by induction on $p$. Fix a linear extension and compare an ideal $I$ with a prefix $J$ of this extension. Then $X=I-J$ and $Y=J-I$ are convex in the poset. An element $x\in X$ and an element $y\in Y$ are incomparable. Indeed $x<y$ would put $x$ in the prefix $J$, and $y<x$ would put $y$ in the ideal $I$. Since occurrences at equal or dependent heights are comparable by definition, every height of $X$ is independent of every height of $Y$. In particular the $2$ height sets are disjoint, and their elements differ by elements of $G\cup(-G)$.

If either of $X,Y$ has no distinct dependent heights it is an antichain. Indeed repeats would force an intervening distinct dependent height by convexity, and comparability would require a chain of covers inside the set.

For $p\leq1$ one of $X,Y$ must be an antichain. Take $J$ of size $\# I$, so that both differences have size at most $m$. In each residue chain the $2$ initial segments therefore differ in length by at most $m$, giving a constant bound. For a sharper bound on the total number of ideals, take instead the first prefix making $X$ an antichain. Unless the prefix is empty, the last element added belongs to $I$, so $Y$ has not changed and is an antichain too. Then $X$ lies among the minimal elements of the suffix and $Y$ among the maximal elements of the prefix. Each residue class modulo $m$ is a chain, so there are at most $m$ such elements on each side. With $n+1$ prefixes this gives at most $2^m\cdot2^m(n+1)=4^m(n+1)$ ideals in total.

For $p\geq2$ use again $\#J=\#I$ and discard the cases with an antichain difference, already bounded. Let $A_X,A_Y$ be the heights of the $2$ differences. There are boundedly many possibilities for these sets for fixed $J$. Indeed $X$ contains a minimal element of the suffix and $Y$ a maximal element of the prefix, with at most $m$ choices for each. Every height in the opposite set differs from this height by an element of the finite set $G\cup(-G)$. Also, pairs of distinct dependent heights taken in $X$ and in $Y$ are mutually independent, so
\[
 p(A_X),p(A_Y)\geq1,\qquad p(A_X)+p(A_Y)\leq p.
\]
For fixed height sets, $X$ is an ideal in the largest ideal of the suffix using only $A_X$, obtained by taking the union of all such ideals. Likewise $Y$ is a filter in the largest filter of the prefix using only $A_Y$. These subposets are convex, so their induced orders are still reduced syllable orders, also after reversal. For a fixed common size of the differences the induction bounds multiply to $O_D((n+1)^{p-2})$. Summing over the common size proves the claim. Summing now over $\# I$ gives $O_D((n+1)^{m'})$ ideals.

In general put $q=\gcd D^+$. The heights in different residue classes modulo $q$ are independent. Each class after rescaling uses the Arf monoid $S/q$, which has finite complement since its greatest common divisor is $1$. Its second multiplicity is $m'/q$. The poset is a disjoint union of the $q$ corresponding reduced posets, so multiplying their bounds gives the announced exponent. Finally apply the projection construction of Theorem~\ref{afmatrix}. The explicit bound follows from the case $p\leq1$ since $m'=1$ for the indicated sets.
\end{proof}

\section{The exceptional affine space}

We now take $D=\{0\}$. Factors at distinct heights commute in the trace calculation, while at a given height we retain the entire ordered list of letters. Without the sphere sums we can see this order already in small matrices. For instance
\[
 x_1=e_{12},\qquad x_2=e_{13}
\]
in size $3$, with the other coordinates zero, satisfy the relations. Only walks on a single edge can survive. But $x_1x_1^*x_2=x_2$ and $x_2x_1^*x_1=0$. We will see that such rectangular blocks account for all the extra points.

For a finite matrix point on $H$, let $B$ be the algebra spanned by the balanced words, meaning those of final displacement zero. Write $B_+,B_-$ for the subalgebras given by walks staying respectively above and below the origin, allowing returns to $0$. They are $*$-algebras, since taking the adjoint reverses a closed walk. They generate $B$ by cutting at the successive returns, and commute with one another since their edge heights are disjoint.

\begin{samepage}
\begin{lem}\label{aflayers}
Every irreducible point has one of the following forms.
\begin{enumerate}
\item Both $\sum_i x_ix_i^*$ and $\sum_i x_i^*x_i$ are invertible.
\item There is an orthogonal decomposition $H=K_0\oplus\ldots\oplus K_l$ with $x_i K_0=0$ and $x_iK_{h+1}\subset K_h$. For each edge the maps $A_i=x_i|_{K_{h+1}}:K_{h+1}\to K_h$ satisfy
\[
 \sum_i A_i A_i^*>0,\qquad \sum_i A_i^*A_i>0
\]
on their respective spaces, and the level projections belong to $B$.
\end{enumerate}
The second case includes the zero point with $l=0$.
\end{lem}
\end{samepage}
\begin{proof}
Let $P_n$ project onto the sum of the ranges of all products of $n$ letters $x_i$, and let $Q_n$ use the adjoints instead. These decrease from $1$ to eventual values $P_\infty,Q_\infty$. We have $P_n\in B_+$ by taking the support projection of the sum of $ww^*$ over the indicated products, and likewise $Q_n\in B_-$. In particular the projections all commute.

Since $P_n$ commutes with every $x_j^*x_i$, the spaces $x_i(1-P_n)H$ are orthogonal to all $x_j P_nH$. The latter span $P_{n+1}H$, so by this argument and its adjoint version
\[
 P_{n+1}x_i=x_iP_n,\qquad Q_n x_i=x_iQ_{n+1}.
\]
Decompose by the differences $P_r-P_{r+1},Q_s-Q_{s+1}$, using the eventual projections for index $\infty$. Thus $x_i$ sends the joint layer $(r,s)$ to $(r+1,s-1)$, killing $s=0$, with infinity unchanged. The adjoints shift the other way.

A nonzero layer $(\infty,s)$ with largest finite $s$ would receive no input, whereas the $x_iP_\infty H$ span $P_\infty H$. The dual argument excludes $(r,\infty)$ with $r$ finite. Irreducibility leaves either $(\infty,\infty)$ or a single chain $K_h$ of layers $(l-h,h)$. The range formulas in both directions give the strict positivity on every edge.
\end{proof}

We use the same calculation on the whole space in the first case and on an edge in the second. Let $A_i:F\to E$ have both sums strictly positive. If an algebra $C$ on $F$ commutes with every $A_i^*A_j$, put
\[
 M=\sum_i A_i A_i^*,\qquad \Phi(b)=M^{-1}\sum_i A_i b A_i^*\qquad (b\in C).
\]
The sum on the right commutes with $M$ by expanding both products. Hence $\Phi$ preserves adjoints when $C$ is a $*$-algebra. We have
\[
 \Phi(b)A_i=A_i b,\qquad A_i^*\Phi(b)=b A_i^*.
\]
The first formula proves multiplicativity since the ranges span $E$, and injectivity since the common kernel is zero. In particular the image commutes with all $A_i A_j^*$.

\begin{samepage}
\begin{thm}\label{afchain}
In the first case of Lemma~\ref{aflayers} the $x_i$ are weighted shifts on a common cycle with scalar weights. In the second case there are spaces $E_j,F_j$ for $0\leq j<l$ such that
\[
 K_h=\bigotimes_{j<h} F_j\otimes\bigotimes_{j\geq h} E_j.
\]
On going from $K_{h+1}$ to $K_h$, the letter $x_i$ acts by a matrix $a_{ih}:F_h\to E_h$ on factor $h$ and by the identity on the others. Conversely any such tensor chain gives a matrix point.
\end{thm}
\end{samepage}
\begin{proof}
In the first case take $A_i=x_i$ and $C=B_+$. The map $\Phi$ takes values in $B_+$, so is onto by finite dimension. Thus the $x_ix_j^*$ are central in $B_+$. For $b\in B_+$ we have
\[
 x_i b x_j^*=\Phi(b)x_i x_j^*.
\]
Since an automorphism preserves the center, induction on the length of positive excursions gives commutativity of $B_+$. The same holds for $B_-$, so $B$ is commutative.

For atoms $p,q$ of $B$, each nonzero block $p x_i q$ is a scalar times a unitary between the corresponding spaces. Indeed its products with its adjoint in either order are scalar on the respective spaces. The same calculation with $i,j$ makes the blocks at $(p,q)$ proportional. Distinct nonzero blocks cannot share just one endpoint, since for instance $p x_i q x_j^*p'=0$ for $p\ne p'$. Full supports therefore give disjoint cycles. On one cycle identify the spaces by the edge unitaries except at the last edge. Any eigenline of the remaining unitary gives a reducing cycle of lines. This proves the assertion by irreducibility.

In the second case the compression of $B$ to $K_h$ is all of $\mathcal L(K_h)$, since the point is irreducible and only balanced words can return to this level. The commuting images of $B_+,B_-$ thus give
\[
 K_h=L_h\otimes R_h,\qquad
 B_+|_{K_h}=\mathcal L(L_h)\otimes1,\qquad B_-|_{K_h}=1\otimes\mathcal L(R_h).
\]
Indeed each image has scalar center and the $2$ generate the full matrix algebra. We have $L_l=R_0=\mathbb C$ by the endpoint conditions.

Apply $\Phi$ to the edge $K_{h+1}\to K_h$ with $C=B_+|_{K_{h+1}}$. Its image lies in $B_+|_{K_h}$ by the excursion formula, and the adjoint calculation gives the reverse embedding for $B_-$. We thus have unital embeddings
\[
 \mathcal L(L_{h+1})\to\mathcal L(L_h),\qquad
 \mathcal L(R_h)\to\mathcal L(R_{h+1}).
\]
Choosing tensor coordinates backwards for $L$ and forwards for $R$ makes them the usual amplifications with $L_h=E_h\otimes L_{h+1}$ and $R_{h+1}=R_h\otimes F_h$. The intertwining formulas now force each edge map to act only on the indicated factor, after reordering the tensor factors.

Conversely, from any initial level, matched walks either both leave the interval or both stay in it. In the latter case the ordered letters at each edge agree and they act on separate factors. Hence the products agree.
\end{proof}

The cycles satisfy all crossings, including those at equal heights. In particular every finite point admitting an invertible linear combination of the coordinates satisfies the relations for $D=\emptyset$. Indeed every linear combination on a chain is nilpotent. Thus testing only on this open set gives extra vanishing relations, as the initial example shows.

\section{The cost of keeping the order}

Write $K(d)=K_{\{0\}}(d)$ and assume $N\geq2$. We give a finite formula for $K(d)$, using a line segment with a marked initial and final vertex. We call the interval between these vertices the middle and the $2$ remaining intervals the tails. The middle may be empty.

Give each tail edge the number $4$ and each middle edge a number $1$ or $3$. Their sum is the cost. Assign $2$ dimensions to the sides of each edge as follows.
\[
 \begin{array}{c|c}
 \text{number}&\text{side dimensions}\\ \noalign{\vskip2pt}\hline\noalign{\vskip2pt}
 4&2\text{ towards the middle},\ 1\text{ outwards}\\
 1&1,\ 1\\
 3&2,\ 1\text{ in either order}
 \end{array}
\]
The weight of a vertex is the product, over all the edges of the segment, of the dimension on its side. Write $W$ for the least total vertex weight over the choices at the $3$'s. This is just the dimension formula of Theorem~\ref{afchain}.

\begin{samepage}
\begin{thm}\label{afcost}
For $d\geq1$ we have
\[
 K(d)=\max\big(\{d\}\cup\{W\mid \text{cost}\leq d,\ \text{some edge has number }3\text{ or }4\}\big).
\]
In particular $K(d)$ has order $2^{d/4}$, with absolute comparison constants.
\end{thm}
\end{samepage}
\begin{proof}
First take any of the indicated segments. There is a walk from the initial to the final vertex with precisely the given edge counts, by taking an Euler trail in the graph with these multiplicities. At each edge the successive directions alternate. In reading the product from left to right write $A_i$ for the matrix of the first direction, using $a_i$ or $a_i^*$ accordingly. At the visits to this edge prescribe the following local polynomials,
\[
 P_1=A_1,\qquad P_3=A_1 A_1^* A_2-A_2 A_1^* A_1,\qquad
 P_4=[A_1 A_1^*,A_2 A_2^*].
\]
That is, expand independently at each edge and insert the letters at the prescribed visits with the product of the signs. This gives one polynomial of the indicated cost.

All scalar cycles kill it. On a chain each contributing block is a tensor product of the local expressions. The commutator forces dimension at least $2$ on the starting side of the edge, and the triple forces at least one of the $2$ dimensions to be at least $2$. Extra factors outside the visited interval only increase dimensions. Thus every detecting point has size at least $W$. The polynomial survives in the prescribed dimensions. For the commutator take the columns $(1,0)^t,(1,1)^t$, and for the triple take the $2$ coordinate columns or the $2$ coordinate rows. Hence the polynomial lies outside $J_{\{0\}}$.

This also gives $K(d)\geq d$ for $d\geq3$, by putting one $3$ as centrally as possible among $d-3$ edges numbered $1$. The sum is $d-1+[(d-1)/2]$. In degree $2$ use $[x_1,x_1^*]$, which survives on one edge and vanishes on scalars. Degree $1$ is immediate.

For the upper bound a surviving constant is detected at zero. Otherwise select a surviving trace word. We may fix its $2$ counts of upward and downward steps, since scaling all coordinates by a complex scalar separates these components. Its initial and final levels determine a block of the chain on its visited interval. Write $t$ for the number of visits to a given edge. Different lists of counts are separated by scaling the matrices independently at the edges. At fixed counts the traces are exactly the ordered local words, since all distinct heights commute.

Here is a rectangular test for a chosen local word of length $t$. Use the following paths on basis vectors of alternating parity, with the $2$ parities on opposite sides of the edge,
\[
 \begin{array}{c|c}
 2q & 0\to1\to\ldots\to q\to q-1\to\ldots\to0\\
 2q+1 & 0\to1\to\ldots\to q+1\to q\to\ldots\to1 .
 \end{array}
\]
In the second row for $q=0$ take just $0\to1$. The first basis vector lies on the starting side. Take generic matrices and use the product of their indicated entries in the entry from the first to the last vertex, reading row to column. This monomial determines the word. Indeed the directed arrows have a unique Euler order from the specified start, since returning too early would cut off the unvisited part of the path. The matrix entries and their conjugates can be treated as independent variables by the invertible change to real and imaginary parts. For odd length we can also reverse the entire path to interchange the $2$ dimensions, placing the letters in their original order along the reversed traversal. Taking these monomials together at all edges separates the chosen trace.

We compare the resulting total dimension with the stated maximum. Each even count is on a tail and each odd count in the middle. Replacing $t>4$ by $t-4$ decreases each of its $2$ basis counts by one. Both counts are at least $2$ for $t\geq5$, so each old dimension is at most twice the new one. Append a $4$ at the outer end of a tail. This doubles all old vertex weights computed with the reduced count, and adds a vertex. Thus the least sum for the old paths is bounded by the least sum for the new ones, since every new orientation gives the corresponding old one.

We are left with $1,2,3,4$. A $2$ has dimensions $1,1$. Moving it towards the middle across a $4$ can only increase the sum, since we duplicate the larger of $2$ neighboring weights instead of the smaller. Absorb the resulting innermost $2$'s into the middle as $1$'s without changing the weights. This proves the bound when a $3$ or $4$ remains. If the original counts were all $1$ or $2$ and some $2$ occurred, the number of vertices is at most $d$. For all $1$'s the word goes straight in one direction, and scalar weights on a cycle of its length separate the labels at the successive distinct heights. Smaller witnesses can be padded with zero blocks.

Finally let the tails have $L,R$ edges and let $n$ of the $b$ middle edges carry $3$. Put the larger side on the left for the first $[n/2]$ of these and on the right for the others. Every middle weight is at most $2^{L+R+\lceil n/2\rceil}$, and the $2$ tails decrease geometrically away from the middle. Since $4(L+R)+b+2n\leq d$, this gives
\[
 W\leq (b+3)2^{L+R+\lceil n/2\rceil}
 \leq \sqrt2(b+3)2^{-b/4}2^{d/4}.
\]
One tail of length $[d/4]$ alone gives $2^{[d/4]+1}-1$ for $d\geq4$, proving the last assertion.
\end{proof}

In fact the optimization can be done explicitly. The small oscillations in the answer arise from balancing the tails and deciding whether to keep a single triple.

\begin{samepage}
\begin{cor}\label{afexplicit}
For $1\leq d\leq4$ we have $K(d)=d$. For $d\geq5$ write
\[
 d=4t+k,\qquad 2\leq k\leq5,\qquad
 A_t=2^{[t/2]},\qquad B_t=2^{t-[t/2]} .
\]
Then the least testing size is given by
\[
 K(d)=
 \begin{cases}
 (k+3)2^t-A_t-B_t& (2\leq k\leq4),\\
 9\cdot 2^t-A_t-2B_t& (k=5).
 \end{cases}
\]
In particular $K(8)=11$, $K(16)=50$ and $K(24)=212$.
\end{cor}
\end{samepage}
\begin{proof}
A maximizing segment can be taken to have full cost, by inserting $1$'s. If there are at least $2$ $3$'s, replace the first and last by $1$'s and append a $4$ on a tail. For any choice at the other triples we could have oriented the original $2$ with the larger dimensions pointing outwards. Together they would multiply each weight by at most $2$, whereas the new edge doubles every old weight and adds a vertex. Thus at most one $3$ is needed.

For $s=L+R$ tail edges put $a=2^L$, $b=2^R$ and $x=ab=2^s$. By reflection take $a\leq b$. With $u$ middle edges all numbered $1$, the sum is $(u+3)x-a-b$, by geometric summation. Its maximum for fixed $s$ is
\[
 F_s(u)=(u+3)2^s-A_s-B_s .
\]
The case $s=0$ here is excluded by the segment condition. Now
\[
 F_{s+1}(u-4)-F_s(u)=(u-5)2^s-A_s .
\]
Thus among the segments with no triple the maximum for $d\geq6$ occurs at $s=t$, $u=k$.

With one triple and $u$ ones let $v$ ones precede the triple. Before doubling either side the sums to its left and right are $(v+2)x-b$ and $(u-v+2)x-a$. Adding the smaller of these sums gives
\[
 (6+3u/2)x-3(a+b)/2-\big|(2v-u)x+a-b\big|/2 .
\]
For even $u$ take $v=u/2$, and for odd $u$ take $v=(u+1)/2$, since $0\leq b-a<x$. In both cases balancing the tails maximizes the result. Indeed the penalties $a+2b$ and $2a+b$ are minimized at the closest powers of $2$ with the prescribed product, as seen by replacing $(a,b)$ by $(2a,b/2)$ when $b\geq4a$. We obtain
\[
 \begin{cases}
 (6+3u/2)2^s-A_s-2B_s& (u\text{ even}),\\
 (6+(3u-1)/2)2^s-2A_s-B_s& (u\text{ odd}).
 \end{cases}
\]
For $u=0,1$ this is bounded by $F_s(u+3)$, and for $u\geq3$ by $F_{s+1}(u-1)$, using $A_{s+1}+B_{s+1}=2A_s+B_s$. The remaining case $u=2$ occurs at $k=5$, $s=t$, and improves on $F_t(5)$ by $2^t-B_t$. This includes $d=5$, when the triple alone with $2$ ones gives $6$. The initial degrees follow directly from Theorem~\ref{afcost}, whose lower bound $d$ for $d\geq3$ was already obtained by segments.
\end{proof}

Here are optimal segments for $d=5$ and $d=8$, with the numbers on the edges and the weights at the vertices. The initial and final vertices are circled. The weights add up to $K(5)=6$ and $K(8)=11$.
\[
\begin{tikzpicture}[scale=1.1]
\foreach \i/\n in {0/1,1/3,2/1}{\draw[thick,magenta] (\i,0)--(\i+1,0); \draw (\i+0.5,0.3) node {\small $\n$};}
\foreach \i/\w in {0/2,1/2,2/1,3/1}{\fill (\i,0) circle (1.6pt); \draw (\i,-0.35) node {\small $\w$};}
\draw (0,0) circle (3.5pt); \draw (3,0) circle (3.5pt);
\begin{scope}[xshift=5cm]
\foreach \i/\n in {0/1,1/1,2/1,3/1,4/4}{\draw[thick,magenta] (\i,0)--(\i+1,0); \draw (\i+0.5,0.3) node {\small $\n$};}
\foreach \i/\w in {0/2,1/2,2/2,3/2,4/2,5/1}{\fill (\i,0) circle (1.6pt); \draw (\i,-0.35) node {\small $\w$};}
\draw (0,0) circle (3.5pt); \draw (4,0) circle (3.5pt);
\end{scope}
\end{tikzpicture}
\]
In the first segment the triple is oriented with its dimension $2$ on the left.

The program \texttt{sizes.py} enumerates the segments and orientations directly through degree $24$. The program \texttt{traces.py} checks the matrix entries of Section~2 in $2$ coordinates through degree $6$ for $12$ forbidden sets, and the colored walks of Lemma~\ref{walk} for binary lists of length at most $12$. The program \texttt{walks.py} builds these walks for all Arf sets of small conductor, with common divisor up to $3$. The program \texttt{chains.py} recomputes the formula of Corollary~\ref{afexplicit} from the dimensions in Theorem~\ref{afchain}, and checks that random tensor chains satisfy the relations. It also checks that through degree $9$ each witness of Theorem~\ref{afcost} survives in size $K(d)$ and vanishes on every chain of smaller size.

The exceptional classification also gives lower bounds when a positive distance is forbidden. We use a short interval on which the rule looks exceptional.

\begin{samepage}
\begin{thm}\label{lower}
Suppose $N\geq2$, $0\in D$ and $m=\min D^+$ exists. Then for some $c_m>0$ we have
\[
 K_D(d)\geq c_m\left(\frac{d}{\log(d+1)}\right)^m
\]
for all $d\geq1$. For $N\geq3$ the same lower bound holds for testing the sphere ideal on complex matrix points.
\end{thm}
\end{samepage}
\begin{proof}
Fix $k\geq1$ and put $L=\lceil\log_2(2k)\rceil$. Pick $2k$ different words of length $L$ in $2$ letters and substitute them into the standard polynomial
\[
 \sum_{\sigma\in S_{2k}}\operatorname{sgn}(\sigma)
 Z_{\sigma(1)}\ldots Z_{\sigma(2k)} .
\]
The resulting polynomial $P$ is nonzero in the free algebra, by cutting the words into consecutive pieces of length $L$. By the Amitsur-Levitzki theorem \cite{al} it vanishes in every size at most $k$.

Use $Q=P(x_2 y_1,x_3 y_1)$ for $N\geq3$, replacing $x_3$ by $x_1$ if $N=2$. Take the polynomial
\[
 f=Q(x_1 Q)^{m-1} y_1^{m-1},
 \qquad \deg f=4mkL+2(m-1).
\]
Its walks use the $m$ edges at heights $0,\ldots,m-1$. At each edge we perform the same test $Q$ before moving on. The site lists distinguish all terms in the expansion, so $f\notin J_D$. For $N\geq3$ it also survives the sphere sums. In the site model take $a_1=b_1=1$, let $a_2,a_3$ be free letters and all other generators zero, using independent tensor factors at the different sites. This algebraic evaluation suffices for nonvanishing and gives a tensor product of copies of $P$.

Now suppose a matrix point $X$ of size $n$ detects $f$ on the affine space. With $V$ the upper shift on $m+1$ vertices, form the point
\[
 \widetilde X_i=X_i\otimes V .
\]
This is a point for $D=\{0\}$. Indeed matched walks either both leave the interval, or all their crossings take place at positive distances less than $m$ and the original point supplies the equality. The block at the first vertex still detects $f$.

Choose an irreducible summand detecting $f$. All products of $m+1$ upward letters vanish, so Theorem~\ref{afchain} gives a chain of length at most $m$, since every edge has full joint range. The walk of $f$ requires length at least $m$. Thus it starts at level zero in the row convention. At each edge $h$ the polynomial $Q$ acts on the factor $E_h$ of the starting space. By the matrix identity we need $\dim E_h>k$ at every edge. The starting space is spanned by the ranges of products of $m$ upward letters, so lies in the first copy of $\mathbb C^n$ of the original line. Hence
\[
 n\geq\dim K_0=\prod_{h=0}^{m-1}\dim E_h\geq(k+1)^m .
\]
Choosing $k$ of order $d/\log(d+1)$ with the indicated degree at most $d$ proves the bound, decreasing the constant for the initial degrees.
\end{proof}

\section{Graph products and periodic models}

We will need a way of doing the trace calculation with coefficients in algebras having relations of their own. Given a graph $\Gamma$ with algebras $A_v$ over a field at its vertices, their graph product is their free product with commutation imposed along the edges. We use algebraic tensor products and graph products throughout. For the operator algebra construction see Caspers and Fima \cite{cfima}.

Choose vector space decompositions $A_v=F1\oplus A_v^\circ$. Call a sequence of vertices reduced when between any $2$ occurrences of the same vertex there is a vertex distinct from it and not joined to it. Identify sequences differing by shuffles of adjacent commuting vertices, permuting their tensor factors accordingly. The following is the algebra version of the normal form of Green \cite{green} for graph products of groups.

\begin{samepage}
\begin{lem}\label{normal}
The vector space of the graph product is the direct sum, over reduced sequences up to shuffles, of the spaces
\[
 A_{v_1}^\circ\otimes\ldots\otimes A_{v_l}^\circ,
\]
with a scalar summand for the empty sequence.
\end{lem}
\end{samepage}
\begin{proof}
These spaces span, by multiplying any $2$ factors at a vertex that can be brought together, and splitting off the scalar part. To see independence use the displayed direct sum as a representation space. For each vertex $v$ a reduced sequence has at most one occurrence of $v$ that can be shuffled to the beginning. Removing it leaves a sequence with no such occurrence. Thus the direct sum identifies with $A_v\otimes H_v$, where $H_v$ is the part with no initial $v$ available. Let $A_v$ act by left multiplication on the first factor. For adjacent vertices $v,w$ the removal tests do not affect one another. We have a simultaneous decomposition with first factors $A_v\otimes A_w$, so these actions commute. Acting on the empty tensor by any reduced product recovers its tensor. This proves independence.
\end{proof}

We give separate matrix arguments for the $2$ settings. In the complex case we need to preserve norm estimates at each vertex.

\begin{samepage}
\begin{lem}\label{graph}
A finite graph product of complex $*$-algebras separated by finite dimensional $*$-representations is again separated by such representations. In testing a nonzero reduced expression, it suffices first to choose at each vertex a matrix representation injective on the span of $1$ and the factors occurring there. The second stage preserves the norm of every matrix at each vertex.
\end{lem}
\end{samepage}
\begin{proof}
Finite direct sums give the specified injectivity. On terms of greatest reduced length the resulting map is a direct sum of tensor products of maps modulo scalars, by Lemma~\ref{normal}. This proves survival in the graph product of the full matrix algebras $M_{n_v}(\mathbb C)$.

At a vertex of size $n$ take the basis $W_{ab}=U^a V^b$ given by the cyclic shift $U$ and the diagonal matrix $V$ of successive powers of a primitive $n$-th root. Its multiplication is addition in $\mathbb Z_n^2$ up to scalar factors. Let $G$ be the graph product of these finite groups. Map each basis element at $v$ to
\[
 [(a,b)_v]\otimes W_{ab}^{(v)}
 \quad\text{in}\quad
 \mathbb C[G]\otimes\bigotimes_v M_{n_v}(\mathbb C),
\]
using its own tensor factor. This is a $*$-homomorphism by the multiplication rule. Different reduced products of nonscalar basis elements, up to shuffles, give distinct group elements. Indeed the group algebra of a graph product is the graph product of the group algebras by their universal properties, so Lemma~\ref{normal} applies to the group bases. Thus the map is injective.

Graph products of residually finite groups are residually finite by Green \cite{green}, see also Berlai and Ferov \cite{bf}. A version of this argument with commutative vertex algebras appears in \cite{curves}. Use a finite quotient injective on the finite support in question, by separating the pairwise differences simultaneously. Its left regular representation finishes the proof. Each restriction to a full matrix algebra is a unital $*$-homomorphism, hence isometric.
\end{proof}

Over a general field an augmentation is a homomorphism to $F$. Its kernel is called the augmentation ideal.

\begin{samepage}
\begin{lem}\label{auggraph}
Suppose each vertex algebra of a finite graph is finitely generated and separated by powers of its augmentation ideal. The graph product has the same properties. In particular its finite dimensional representations separate its elements.
\end{lem}
\end{samepage}
\begin{proof}
Use the augmentation ideals $M_v$ as complements. In the summand of a reduced sequence give a tensor with factors in $M_{v_i}^{r_i}$, $r_i\geq1$, filtration degree at least $\sum_i r_i$. The spans with lower bound $r$ form a multiplicative filtration. Indeed multiplication within a vertex adds the lower bounds and produces no scalar term. Thus the $r$-th power of the graph augmentation ideal is contained in the $r$-th filtration space.

In a fixed nonzero summand of length $l>0$, choose $k$ so large that reducing modulo $M_v^k$ is injective on the finite spans of factors involved. This is possible by separation and finite dimension. The chosen tensor sum survives, while the filtration space of degree greater than $l(k-1)$ maps to zero on this summand. Scalars are detected by the augmentation. Finally the quotient by each power of the augmentation ideal is finite dimensional, by using words in a finite generating set centered at the augmentation. Use its left regular representation.
\end{proof}

Take copies of an algebra $A$ at all heights $h\in\mathbb Z$, joining distinct heights at distances outside $D$. Write $G_I$ for the graph product on $I\subset\mathbb Z$ and $T$ for the shift on the whole line.

\begin{samepage}
\begin{lem}\label{period}
Suppose $D^+\ne\emptyset$, or $D=\emptyset$ with $A$ commutative. If all the finite interval products are separated by matrix representations, then so is
\[
 G_{\mathbb Z}[t,t^{-1}]_T.
\]
We can take $t$ to be a permutation matrix. This holds also for $*$-representations with $t$ unitary.
\end{lem}
\end{samepage}
\begin{proof}
Take a nonzero sum $\sum_j c_j t^j$ and an interval containing the supports of all the $c_j$. Choose a representation of this interval detecting one nonzero coefficient. Choose a period $P$ greater than both the diameter of the interval and the spread of the exponents. We require also that forbidden pairs in the interval stay forbidden when either site is translated by a nonzero multiple of $P$. For repetitions of one site we require this if $0\in D$.

For $D^+\ne\emptyset$ put $q=\gcd D^+$. All sufficiently large multiples of $q$ belong to $D^+$, since after division by $q$ the additive monoid has greatest common divisor $1$. Indeed the residues modulo its least positive element form the whole residue group, and we can add that element repeatedly. Thus a sufficiently large multiple of $q$ works. If $D=\emptyset$ there is no restriction for distinct sites. In this case repeated copies of one site commute by the assumption on $A$.

Assign the interval representations to their residues and fill the remaining residues by characters or by matrix representations on separate tensor factors. Repeat periodically. This defines a representation $\rho$ of the whole graph product since all required commutations hold, including for repeated residues. On $P$ copies use the block diagonal representation with blocks $\rho T^h$, $0\leq h<P$, and the cyclic permutation with identity blocks in positions $(h,h+1)$ modulo $P$. This implements $T$. In block row zero the exponents occupy distinct columns, so the chosen coefficient survives.
\end{proof}

For $D=\{0\}$ the missing condition on repetitions is essential. In every finite dimensional representation with invertible $t$, each site commutes with all its positive translates. The conjugation map $b\to tbt^{-1}$ is invertible on a finite dimensional space, so its identity power is a linear combination of strictly positive powers. Thus each site commutes with itself as well. This is the obstruction we will meet on the spheres.

\section{Projective cones}

An equation on projective space gives equations at every height. There is a difficulty with this prescription. A walk can return to the same edge after a long excursion, so that the letters on which we wish to impose the equation need not be consecutive. We will compute the extra relations produced by these excursions.

Assume $0\notin D$. In the ordinary polynomial algebra on $z_i,\bar z_i$ we use the bidegree counting the $2$ types of letters. Consider the cone
\[
 Y=\{z\in\mathbb C^N\mid F_j(z,\bar z)=0,\ 1\leq j\leq l\},
 \qquad \deg F_j=(r_j,r_j),\qquad r_j>0.
\]
We allow complex coefficients. Any family of bihomogeneous equations of positive total degree can be put in this form by taking the squared moduli. For instance we can use the homogeneous equations of any complex projective variety. Denote by $K$ the ordinary vanishing ideal of $Y$ in $\mathbb C[z_i,\bar z_i]$ and put $A=\mathbb C[z_i,\bar z_i]/K$. The ideal $K$ is bihomogeneous, by evaluating at $\lambda z$ for all $\lambda\in\mathbb C$.

For a polynomial $F$ of bidegree $(r,r)$ write $F^+$ for the lift obtained from the alternating products
\[
 z_{i_1}\bar z_{j_1}\ldots z_{i_r}\bar z_{j_r}
 \ \to\ x_{i_1}y_{j_1}\ldots x_{i_r}y_{j_r}.
\]
Write $F^-$ for the analogous lift starting with $y$, keeping the labels on the corresponding signs. Both are well defined modulo $J_D$ by the rule at distance $0$. Let $I$ be the $*$-ideal generated by $J_D$ and the $F_j^+$.

In a walk, fix a height $h$. Group consecutive visits to $h$ together as long as every intervening height $k$ has $|k-h|\notin D$. Call each maximal group a block at $h$. The signs in a block alternate, since successive visits to an edge traverse it in opposite directions. A block with $p$ upward and $q$ downward steps can be labelled by any polynomial of bidegree $(p,q)$, using linearity and fixing the other letters. The order of the labels on each sign is immaterial by the crossing rules.

\begin{samepage}
\begin{thm}\label{cone}
For the cone equations above we have
\[
 I_u=I_b=I_{\rm mat}.
\]
This ideal is the linear span of $J_D$ and all walks having one block labelled by a bihomogeneous polynomial in $K$, with the other letters arbitrary. The same answer holds if we impose the $F_j^-$ as well. The matrix size bounds of Theorems~\ref{afmatrix} and \ref{afsecond} apply unchanged, even near the origin.
\end{thm}
\end{samepage}
\begin{proof}
First work on any common invariant dense domain satisfying the given equations. The $c_{ij}=x_i y_j$ generate a commutative $*$-algebra, with $c_{ij}^*=c_{ji}$, and the $2$ by $2$ minors of $(c_{ij})$ vanish by the exchanges at height $0$. Moreover there is no nontrivial identity $\sum f_i^* f_i=0$ in this algebra, by testing on vectors of the domain. Thus the ideal of relations on the real and imaginary parts of the generators is real. By the real Nullstellensatz, see Bochnak, Coste and Roy \cite{bcr}, the $*$-characters separate this algebra.

At a character the matrix $(c_{ij})$ is Hermitian of rank at most $1$, hence of the form $\pm ww^*$. The given equations imply $w\in Y$, since the sign contributes only a factor $(\pm1)^{r_j}$. Thus $F^+=0$ for every balanced bihomogeneous $F\in K$. Also $x_i F^-=F^+ x_i$ by exchanges on one edge. As each term of $F^-$ of positive degree starts with some $y_i$, this gives $(F^-)^*F^-=0$, hence $F^-=0$.

Take the part $T$ of a labelled walk from the first to the last step of the chosen block, inclusive, with label polynomial $P\in K$ of bidegree $(p,q)$. If the first step goes up put $R=\sum_i x_i y_i$, and otherwise put $R=\sum_i y_i x_i$. We claim that
\[
 R^r T=0\qquad (r\geq\max(p,q)).
\]
Indeed the prefix traverses just the chosen edge. In each summand of the prefix select $p$ upward slots and $q$ downward slots. Exchange their labels with the corresponding labels of the block. The matching preserves the positions of all other letters, and all inversions are allowed by the block condition. Thus for each fixed labelling of the prefix before exchange, the new prefix is the alternating lift of a monomial multiple of $P$ of bidegree $(r,r)$. The rest of the walk is independent of the labels of $P$. The claim follows from the balanced case.

By symmetry of $R$ this gives $RT=0$ on the domain, by increasing the power to a power of $2$ and successively halving. In the upward case $y_i T=0$ for all $i$ by positivity. Since each term of $T$ starts with some $x_i$, we get $T^*T=0$. The downward case interchanges $x,y$. This proves the claimed vanishing even on invariant domains.

For the converse, a block is precisely a syllable in the reduced trace description of Theorem~\ref{afmatrix}. Fix the final displacement, a reduced sequence of heights up to permitted shuffles, and the bidegrees of the syllables. Whenever these data come from a walk, all walks giving these data have the same matching of steps up to the allowed crossings, before labelling. Indeed expanding the reduced sequence preserves the relative order of every pair of occurrences at distinct noncommuting heights. Within each block we match each sign separately. Conversely these data are invariant under the allowed matchings. Thus modulo $J_D$ the labellings give the tensor product of the ordinary bihomogeneous polynomial spaces for the blocks. Passing on each factor to the corresponding component of $A$ kills exactly the sum of the tensor kernels of these maps, giving precisely the span in the statement.

Choose a surviving component with the largest number of syllables. A surviving constant alone is detected at zero. Otherwise apply the projection construction of Theorem~\ref{afmatrix} to its ordered set of syllables, taking the parameters $\lambda_s=(\lambda_{is})_i$ independently in $Y$. The new equations hold because the projections at each height are orthogonal and $F_j(0)=0$. As in that proof, reaching the full ideal requires one addition per syllable. Thus the chosen entry in the prescribed bidegree at each occurrence is a nonzero constant times the chosen tensor evaluated on the $\lambda_s$. These evaluations separate the tensor product, since evaluations on $Y$ separate each factor. Different bidegrees can be separated by independent rescalings $\lambda_s\to u_s\lambda_s$ with $u_s\in\mathbb C$. Hence the entry is nonzero for some choice. For $D=\emptyset$ use the scalar parameters of the same proof. This proves the reverse inclusion. The sizes are unchanged, and scaling towards the origin preserves every equation.
\end{proof}

The extra relations are necessary even for a union of $2$ linear spaces. The next word exhibits the effect of an excursion even though its outer labels already give one of the original equations.

\begin{samepage}
\begin{prop}\label{conegap}
Suppose $N\geq2$ and $0,1\notin D$. For $Y=\{z_1\bar z_2=0\}$, the union of $2$ coordinate hyperplanes, impose both alternating lifts of $z_1\bar z_2$ and their adjoints. The resulting ideal $I$ satisfies
\[
 x_1^2 y_1 y_2\in I_u-I.
\]
In fact the common vanishing ideal consists modulo $J_D$ of the span of words with labels $1,2$ in a common block, in any directions.
\end{prop}
\end{samepage}
\begin{proof}
The ordinary vanishing ideal is $(z_1,\bar z_1)(z_2,\bar z_2)$, giving the description by Theorem~\ref{cone}. The outer steps of the displayed word form such a block. But its walk visits the edges at $0,1$ once in each direction, forcing the order ${+}{+}{-}{-}$ from the starting vertex. Each sign occurs once at each height, so its crossing class consists of this single word. It contains no adjacent forbidden factor from the added monomial equations. In the basis of crossing classes their ideal is spanned by classes admitting such a factor, proving the assertion.
\end{proof}

\section{Adjoining a unitary coordinate}

We next transfer vanishing ideals from an arbitrary system of equations to a family of affine Arf manifolds. Adjoin a coordinate $t$ to $x_1,\ldots,x_N$, impose the crossing rules on all $N+1$ coordinates, and require
\[
 tt^*=t^*t=1.
\]
The alternating products $x_i t^*$ can now carry equations of their own. At scalar points the construction amounts to multiplying the coordinates of a solution by a common phase and retaining the phase as a coordinate.

Let $B$ be the $*$-algebra on generators $a_i$ with a given set of $*$-relations. If $0\notin D$, include commutativity of all the $a_i,a_i^*$ in these relations. We denote by $B[D]$ the algebra just described, with the relations of $B$ imposed on $a_i=x_i t^*$. For a $*$-ideal $J$ in $B$ write $\langle J\rangle$ for the ideal generated by its image in $B[D]$.

\begin{samepage}
\begin{prop}\label{adjoin}
We have a canonical algebraic isomorphism
\[
 B[D]\simeq\left(\mathop{*}_{h\in\mathbb Z}^{\Gamma_D}B_h\right)\rtimes\mathbb Z,
\]
where $B_h$ are copies of $B$, the graph joins distinct heights at allowed distances and the action shifts the sites by $1$.
\end{prop}
\end{samepage}
\begin{proof}
The walk formula gives the map to the right by $x_i=a_i t$, with $a_i$ at site $0$. Conversely use the marked crossings of Lemma~\ref{walk}. For $u,v$ among $a_i,a_i^*$ put $ut,vt$ on the marked steps and $t,t^*$ on the other steps. These replacements are alternating, since $a_i^*t=t y_i t$. We get $[u,t^dvt^{-d}]=0$ for every allowed positive $d$. Thus $t^h B t^{-h}$ satisfy all graph relations. The resulting maps are inverse on the generators.
\end{proof}

Crossed products by $\mathbb Z_2$ play the same role for the half-commutation relations $abc=cba$, in the work of Bichon and Dubois-Violette \cite{bdv}.

For a $*$-algebra $C$ denote the intersection of its finite dimensional $*$-kernels by $K(C)$. Given a scalar point $p$ of $B$, let $K_p(B)$ consist of the elements vanishing on all matrix points in some neighborhood of $p$, of radius independent of the matrix size. In $B[D]$ let $K'_p$ use the same test about the family
\[
 (t,x_1,\ldots,x_N)=(U,p_1 U,\ldots,p_N U)
\]
where $U$ runs over permutation matrices of all sizes. Distances are measured by the maximum of the operator norms of the coordinate differences.

\begin{samepage}
\begin{thm}\label{transfer}
If $D^+\ne\emptyset$ or $D=\emptyset$, we have
\[
 K(B[D])=\langle K(B)\rangle,\qquad K'_p=\langle K_p(B)\rangle
\]
with the second equality valid for every scalar point $p$. In the latter test we can even keep $t=U$ at each pole.
\end{thm}
\end{samepage}
\begin{proof}
Restriction to $B$ gives the inclusions from right to left, using
\[
 \|x_i t^*-p_i\|\leq\|x_i-p_iU\|+|p_i|\,\|t-U\|.
\]
For the converse, factoring out $\langle J\rangle$ replaces the vertex algebra by $B/J$ in Proposition~\ref{adjoin}. For $J=K(B)$ apply Lemmas~\ref{graph} and \ref{period} to a surviving Laurent polynomial. If a filler site is needed and the vertex algebra has no character, use any finite dimensional $*$-representation on an independent tensor factor for each such site. The zero quotient is immediate.

For the local assertion take $J=K_p(B)$. Only finitely many elements at finitely many sites enter the reduced expression over $B/J$. Lift the factors of this expression to $B$. The difference from the original polynomial lies in $\langle J\rangle$, so vanishes in some neighborhood of the poles. At each site choose the lifts of a basis of the required finite dimensional span including $1$, lifting $1$ to $1$. Their span meets $J$ trivially. For every $\varepsilon>0$ the matrix representations within $\varepsilon$ of $p$ separate this span, so a finite direct sum is injective there. Replacing the factors by their images preserves the nonzero reduced expression, by independence modulo scalars in the graph product normal form.

Apply Lemma~\ref{graph} to the resulting vertex matrices. The restrictions to the vertex matrix algebras preserve norms, hence all coordinate bounds about $p$. In Lemma~\ref{period} fill unused sites with $p$. The implementing unitary is a cyclic shift of equal blocks, hence a permutation matrix. We have $\|x_i-p_iU\|<\varepsilon$ and can make $\varepsilon$ small enough to kill the difference above. This proves the local equality.
\end{proof}

For $D=\{0\}$ the same description applies after replacing $B$ by its commutative quotient and pulling the ideals back. Indeed the calculation after Lemma~\ref{period} shows that all finite points factor through this quotient at every site. The resulting algebra is the construction with $D=\emptyset$, and the permutation poles are unchanged.

For example, take $0\in D$, $D^+\ne\emptyset$, and let $B$ have self-adjoint generators satisfying a very general lift in the sense of \cite{ideals}. More precisely take a real polynomial $F$ in $N\geq3$ variables with a smooth real zero and use the space of lifts of degree at most $m\geq\max(2,\deg F)$. The local theorem of \cite{ideals} gives $K_p(B)=0$ at every smooth real zero. Thus in the new coordinates the entire defining ideal is recovered near the corresponding permutation poles.

There is a reason for using a family of poles. Suppose $1\notin D$. In a matrix representation put $C$ equal to the image of $B$. Then $C$ commutes with $tCt^*$, so every projection $P\in C$ commutes with $tPt^*$. If $\|t-\lambda 1\|<1/2$ for some $|\lambda|=1$, these projections are at distance less than $1$, hence equal. Thus $t$ commutes with $C$ and $C$ is commutative. Even for a single free self-adjoint generator $a$, the polynomial $[a,t]$ vanishes near every scalar pole but survives globally. Take $a$ diagonal with $2$ distinct entries and $t$ the transposition matrix.

\section{The sphere embedding}

We now impose both sphere equations. Over a field $F$, at each height take a copy of the algebra
\[
 A=F\langle a_1,\ldots,a_N,b_1,\ldots,b_N\rangle
 \Big/\left(\sum_i a_i b_i-1,\ \sum_i b_i a_i-1\right)
\]
when $0\in D$, and take its commutative quotient when $0\notin D$. Denote by $G_I$ the graph product of these algebras at the heights of $I\subset\mathbb Z$, imposing commutation between distinct sites at distance outside $D$. Write $T$ for the shift increasing the height by one on $G_{\mathbb Z}$.

We want to embed $B_D$ in $G_{\mathbb Z}[t,t^{-1}]_T$ by sending $x_i$ to $a_{i0}t$ and $y_i$ to $t^{-1}b_{i0}$. The walk calculation gives the homomorphism. The difficulty with injectivity is that the sphere equations in a graph product can delete steps from the middle of a walk while leaving other steps out of reach. For instance, if $1\notin D$, then
\[
 \sum_i x_i x_j y_l y_i\to a_{j1}b_{l1}.
\]
The remaining loop takes place at height $1$, while the original walk started at $0$. We will keep track of the missing steps.

Take a finite interval $I=[r,s]$ of integer heights, with vertices $r,\ldots,s+1$. Write $W_I(u,v)$ for the space spanned by labelled walks from $u$ to $v$ within the interval, modulo the crossing rules and the $2$ sphere equations applied to subwalks. In particular a sum of immediate returns along one edge, with the same label on both steps, can be erased. Products are concatenations from left to right. There is a map
\[
 \pi_I:W_I(u,v)\to G_I
\]
which writes down the site letters, with no final power of $t$. We will prove injectivity for every $u,v$. A smaller interval gives maps on walk spaces by inclusion, and its graph product embeds by the normal form. We need no assumption on injectivity of the maps on walk spaces.

Here is the first part of the argument. Order the heights of $I$ by
\[
 h\prec k\quad\Longleftrightarrow\quad k-h\in D^+.
\]
This is a strict partial order by additivity. Incomparability here always refers to distinct heights. A standard vertex $u$ is represented by the order ideal $J_u=\{h\in I\mid h<u\}$. A generalized walk visits arbitrary order ideals. An upward step adds its height to the ideal, and a downward step removes it. At each step the resulting set must be an order ideal.

\begin{samepage}
\begin{lem}\label{generalwalk}
For generalized walks from $J_u$ to $J_v$ the site products have exactly the linear relations generated by the following operations.
\begin{enumerate}
\item Exchange adjacent steps at incomparable heights.
\item Within a run at one height use the sphere sums on adjacent opposite steps. If $0\notin D$, also permute labels among steps of the same direction in that run.
\end{enumerate}
All the walks occurring in these operations are again generalized walks with the same endpoints.
\end{lem}
\end{samepage}
\begin{proof}
A step is possible when the bit at its height has the right value, all predecessors are present and all successors absent. This proves the assertion about exchanges. At a fixed height the steps alternate, so deletion of an adjacent pair preserves the state.

If $0\in D$ use the site basis of words avoiding $a_1b_1,b_2a_2$. Indeed these are leading words of the sphere sums for a degree lexicographic order with $a_1$ first among the $a_i$ and $b_2$ first among the $b_i$. There are no overlaps. If $0\notin D$ use the commutative monomials avoiding $a_1b_1$. Whenever this product occurs in a run, the $2$ labels can be moved to its first $2$ positions.

Use the graph product normal form, bringing runs at one height together across incomparable heights and reducing in the site bases. The preceding operations implement every step of this reduction, including a scalar term which deletes a run. In a reduced product of basis elements the order of the syllables is determined up to interchanges at incomparable heights. For each such order the initial ideal determines the alternating directions of every run. In the commutative case only the order of the labels in each direction remains to be chosen. Thus equal reduced products already agree by the stated operations, proving the result.
\end{proof}

To turn a generalized walk into an ordinary one, retain each of its steps as a marked step on the integer line. Join successive marked steps by arbitrary ordinary walks, also joining the initial vertex to the first step and the last step to the final vertex. We call the joining walks bridges. If there are no marks use just one bridge. At every height pair the unmarked steps in order, first with second, third with fourth, and so on. Give the members of each pair the same label and sum independently over the pairs.

To see that the prescription makes sense, compare the current order ideal with the standard ideal of the current position. Only an unmarked step changes the discrepancy at its height. At any marked step the $2$ bits at that height agree, both before and after the step. Thus the unmarked steps at each height occur in opposite pairs, with no mark at that height between the members of a pair.

\begin{samepage}
\begin{lem}\label{bridgelemma}
Assume that $\pi$ is injective for all endpoints on every proper subinterval of $I$. If $r=s$ or $s-r\in D^+$, the sum in $W_I(u,v)$ obtained from a generalized walk is independent of the bridges.
\end{lem}
\end{samepage}
\begin{proof}
It suffices to erase an immediate return inside a bridge, since every joining walk then reduces to the shortest one. If its steps are paired together the sphere equation does this. Otherwise the steps are the end of one pair and the beginning of the next at some height $h$. Suppose that the first pair starts upwards. The relevant comparison, with the other labels suppressed, is
\[
 \sum_{ij}x_i W y_i x_j V y_j
 \quad\text{and}\quad
 \sum_i x_i W V y_i.
\]
Here $W,V$ are loops at $h+1$ staying above the edge $h$. We will commute $W$ with $y_i x_j$ at this vertex and then use $\sum_i x_i y_i=1$.

While $W$ is traversed, the order ideal lacks $h$. Thus every $k>h$ with $k-h\in D^+$ is absent as well. No such $k$ can be marked, and all its occurrences in $W$ are paired internally, starting upwards, since at both ends the physical position is $h+1$. Indeed the physical and generalized bits at $k$ are then both zero, so a pair at $k$ cannot straddle either end of $W$. We sum over these pairs and keep the labels at the other heights fixed, even if some of them are paired outside $W$.

In the site product we can remove all these pairs in decreasing order of height. Indeed between the $2$ members of a pair at $k$ all heights are larger than $k$. Any such height comparable with $k$ is comparable with $h$ by transitivity, and has already been removed. The remaining factors commute with the site at $k$, so the sphere sum applies. Consequently the image of $W$ commutes with the site at $h$.

We can make this comparison on a proper subinterval. For $h>r$ use $[h,s]$. For $h=r<s$ the height $s$ is comparable with $h$ by hypothesis. All its occurrences in $W$ are paired immediate returns and disappear already in the walk space. We can now use $[r,s-1]$. Thus the induction hypothesis gives the desired commutation in the walk space itself. If $r=s$ the loop $W$ is empty. This proves the comparison, and reflection of the line with interchange of $x,y$ proves the other case.
\end{proof}

We record how the crossing construction of \cite{spheres} is used here. If $h<k$ and $k-h\notin D$, the endpoints of $[h,k]$ lie in different components of the graph joining distinct comparable heights. This is the path criterion for the Arf condition. In the construction of Lemma~\ref{walk}, the $2$ extreme edges are each visited once in each direction and the visits to the extremes occur in opposite orders in the $2$ walks.

\begin{samepage}
\begin{prop}\label{connectedinterval}
Under the hypotheses of Lemma~\ref{bridgelemma}, the map $\pi_I$ is injective for all endpoints.
\end{prop}
\end{samepage}
\begin{proof}
The operation of inserting bridges respects the reductions of Lemma~\ref{generalwalk}. For a run take empty bridges between its letters. The sphere sums then apply literally, and a permutation of labels of like signs at that height is allowed when $0\notin D$. Deleting an opposite pair of marked steps does not change the pairing of the unmarked steps.

For an exchange at heights $h,k$ with $h<k$ use the $2$ balanced walks just described. In each walk mark the desired step at each extreme in its prescribed direction. Use common bridges to and from the common base of these walks. The crossing matching respects all marked steps and preserves the order of the unmarked steps at each height, since the matching preserves order within each color. Thus the summations over unmarked pairs correspond, and the $2$ expressions agree in the walk space. Lemma~\ref{bridgelemma} allows these choices of bridges.

On ordinary walks we can use empty bridges throughout. We have therefore obtained a left inverse on the image of the walk space, by Lemma~\ref{generalwalk}.
\end{proof}

\section{Splitting an interval}

There remains a different difficulty when the extreme heights are independent. In this case the $2$ ends of the interval can communicate through a crossing relation. We will use the whole middle part of this relation.

Suppose $r<s$ and $s-r\notin D$. Color the component of $r$ in the comparability graph blue and its complement red. Write $B,R$ for the sets of heights of the $2$ colors. Every blue site commutes with every red site, so
\[
 G_I=G_B\otimes G_R .
\]
Compress the successive runs of one color to single edges. The resulting line has an even number $2l$ of edges, starting with blue and ending with red. Let $c$ be the original vertex at the division between runs $l$ and $l+1$.

For a set of heights $E=B$ or $R$, keep its edges in order and collapse all the other edges to points. Denote the image of $c$ by $c_E$. In this compressed line we keep the original height labels for the site product. Let $L_E\subset G_E$ be the algebra spanned by the site products of ordinary loops at $c_E$. Write $L_E^-,L_E^+$ for the versions using only edges to the left, respectively to the right, of $c_E$. Cutting a loop at its returns to $c_E$ shows that these $2$ subalgebras generate $L_E$.

\begin{samepage}
\begin{lem}\label{colorlift}
Suppose $\pi$ is injective on all proper subintervals. There are homomorphisms
\[
 \sigma_B:L_B\to W_I(c,c),\qquad \sigma_R:L_R\to W_I(c,c)
\]
lifting the inclusions in $G_I$. One-sided loops can be lifted on the corresponding side, and $\sigma_B(L_B)$ and $\sigma_R(L_R)$ together generate $W_I(c,c)$.
\end{lem}
\end{samepage}
\begin{proof}
A compressed blue loop can be lifted by inserting walks across the missing red edges to join successive blue steps, starting and ending at $c$. Use shortest bridges. Pair the inserted red steps in order at each height and sum as before. In the site product the red letters can be moved past all the blue ones. Their subsequence is a loop on the red line with the successive traversals of each edge paired. It reduces to $1$ by summing the innermost returns first. Indeed each pair goes away from the base on its first step and back towards the base on its second step.

All blue lifts can be made in $[r,s-1]$, since the last edge is red. By injectivity there, a linear combination of lifts is determined by its blue site product, and products are preserved. This gives $\sigma_B$ after inclusion into $W_I(c,c)$. Likewise use $[r+1,s]$ for $\sigma_R$. For a one-sided loop these same lifts stay on the corresponding side.

Any loop at $c$ splits into one-sided loops. On either side, retaining just the steps of one color gives a loop on that color's compressed line. The product of the $2$ lifts has the same site image as the original one-sided loop. By injectivity on that half interval they agree, proving generation.
\end{proof}

The pairs $\sigma_B(L_B^-),\sigma_R(L_R^-)$ and $\sigma_B(L_B^+),\sigma_R(L_R^+)$ commute by injectivity on each half. Also $\sigma_B(L_B^+)$ and $\sigma_R(L_R^-)$ commute by injectivity on $[r+1,s-1]$, since these lifts miss both extreme edges. If this last interval is empty both algebras are scalar. The essential point is the remaining pair.

\begin{samepage}
\begin{lem}\label{middletrips}
Under the same induction hypothesis we have
\[
 [\sigma_B(L_B^-),\sigma_R(L_R^+)]=0
\]
inside the walk algebra at $c$.
\end{lem}
\end{samepage}
\begin{proof}
On a one-sided line the loop algebra is generated by the walks going straight to the end and straight back, with arbitrary labels on both legs. Indeed cut a loop at its returns to the base. In a single excursion, whenever the interior is a product $P Q$, use
\[
 x_i P Q y_j=\sum_k (x_i P y_k)(x_k Q y_j)
\]
for a first step upwards, and the reversed formula for a first step downwards. Induction on the length of the line gives monotone outward and return legs. A shorter trip extends to the end by inserting successive sphere sums at its turning point.

Thus it suffices to take one full trip to the left on the blue line and one full trip to the right on the red line. Lift these as full trips on the original line, with the other color paired on the outward and return legs. In particular these lifts are calculated within the respective half intervals.

On the line of $2l$ alternating runs take the walks of Lemma~\ref{walk}. From the midpoint make $2l$ straight trips out and back, of lengths
\[
 1,2,\ldots,l-1,l,l,l-1,\ldots,2,1,
 \qquad d_j=\min(j,2l+1-j).
\]
Alternate the sides, starting on the right in the first walk and on the left in the second. Expand the runs to their original lengths. Only the $2$ middle trips reach the ends. For instance when $l=3$ the lists of signed lengths are
\[
 (+1,-2,+3,-3,+2,-1),\qquad
 (-1,+2,-3,+3,-2,+1).
\]

Keep the color immediately to the right of the midpoint. Trip $j$ in the first walk and trip $j+1$ in the second go to the same side. For $j=l$ they agree. Otherwise the extra run on the longer trip is at an even distance on the right or an odd distance on the left, so disappears. The unmatched trips disappear too. For the other color interchange the walks. Thus matching in order within each color preserves directions and heights, and crosses only different colors. The color immediately to the right of the midpoint is blue for even $l$ and red for odd $l$. In either case the entire blue part of the full left trip is matched to the blue part of the full left trip in the other walk. The same holds for the red part of the full right trip.

Put the prescribed labels on these $2$ parts. On all other steps pair each outward traversal with its return in the same trip and sum independently over the labels. The preceding matching respects these pairs, since each retained run and its return go to the same run and return on a single trip. Hence the crossing rule gives equality of the sums. Each trip outside the middle $2$ disappears by the sphere sums. The $2$ middle trips give exactly the lifts in question, in opposite orders.
\end{proof}

We can now return from the midpoint to arbitrary endpoints.

\begin{samepage}
\begin{prop}\label{splitinterval}
If $s-r\notin D$ and $r<s$, injectivity on all proper subintervals implies injectivity of $\pi_I$ on all the spaces $W_I(u,v)$.
\end{prop}
\end{samepage}
\begin{proof}
By the $2$ lemmas the map
\[
 L_B\otimes L_R\to W_I(c,c),\qquad
 b\otimes a\to\sigma_B(b)\sigma_R(a)
\]
is a surjective homomorphism, and its composition with $\pi_I$ is the inclusion in $G_B\otimes G_R$. Thus $\pi_I$ is injective at the midpoint.

Take all labellings $P_i$ of a fixed path from $c$ to $u$, and all labellings $Q_j$ of a fixed path from $c$ to $v$. Write $\bar P$ for the reverse path with the same labels. For $w\in W_I(u,v)$ with $\pi_I(w)=0$ we obtain $P_i w\bar Q_j=0$ at the midpoint. Summing gives
\[
 w=\sum_{ij}\bar P_i(P_i w\bar Q_j)Q_j=0
\]
by repeated use of the sphere sums.
\end{proof}

The program \texttt{sphere.py} confirms the resulting embedding in low degree. Over $\mathbb F_p$, it compares the rank of the images of the words in the graph product model with the dimension of $\mathcal P_D$ modulo the part of the sphere ideal generated in slightly higher degree. The $2$ numbers agree for $10$ sets $D$ through degree $7$ when $N=2$, and through degree $4$ or $5$ when $N=3$. This also shows that the sphere ideal does not acquire new elements of these degrees from higher ones, in this range.

We finish the argument by removing the restriction to a finite interval.

\begin{samepage}
\begin{thm}\label{sphereembedding}
For $N\geq2$, over every field $F$, the homomorphism
\[
 B_D(F)\longrightarrow G_{\mathbb Z}[t,t^{-1}]_T,\qquad
 x_i\to a_{i0}t,\qquad y_i\to t^{-1}b_{i0}
\]
is injective. Here $tut^{-1}=T(u)$, and the second index on a generator indicates the height.
\end{thm}
\end{samepage}
\begin{proof}
The empty interval has only the identity walk. Propositions~\ref{connectedinterval} and \ref{splitinterval} give the induction on the number of heights. Now group a polynomial by the final displacement of its words, starting at $0$. The different groups occur at different powers of $t$. Choose a finite interval containing all the walks. If the image vanishes, injectivity on this interval makes each group zero in its walk space. Forgetting the vertices sends every walk relation to a defining relation or a consequence of the defining relations of $B_D$. Thus the polynomial is zero in $B_D(F)$.
\end{proof}

\section{The sphere ideals}

We apply the embedding to the question of matrix separation. Let $I_D$ denote the inverse image in the free algebra of the $2$ sphere relations as an ideal of $\mathcal P_D$, so that $B_D=\mathcal P/I_D$ over $\mathbb C$. Over $F$ we use the same notation $I_D$ for the split version, so that $B_D(F)=F\langle x_i,y_i\rangle/I_D$.

\begin{samepage}
\begin{thm}\label{splitfinal}
For any field $F$, and every $N\geq2$, we have
\[
 \bigcap_{k\geq1}\ \bigcap_{\pi:B_D(F)\to M_k(F)}\ker\pi
 =
 \begin{cases}
 0& (D^+\ne\emptyset\text{ or }D=\emptyset),\\
 \ker(B_{\{0\}}(F)\to B_\emptyset(F))& (D=\{0\}).
 \end{cases}
\]
In particular this answers the last question of \cite{spheres} affirmatively.
\end{thm}
\end{samepage}
\begin{proof}
We first verify the augmentation hypothesis of Lemma~\ref{auggraph} at a single site, with $x_1=y_1=1$ and the remaining coordinates zero. Here we write $x_i,y_i$ for the site generators. For the commutative sphere, localization at $x_1$ eliminates $y_1$. The localization map is injective since $\sum_i x_i y_i-1$ is primitive and linear in $y_1$ over the polynomial ring in the other variables, hence irreducible. Expanding the remaining variables at our point embeds this localization in a formal power series ring, where the powers of the maximal ideal have zero intersection.

For the free sphere we recall the weighted calculation of \cite{spheres}. Put
\[
 a=x_1-1,\qquad z=x_1+y_1-2,\qquad b=x_2-a,\qquad c=y_2-a .
\]
Keep the other letters. The relations become
\[
 \begin{aligned}
 z+az+ac+ba+bc+\sum_{i\geq3}x_i y_i&=0,\\
 z+za+ab+ca+cb+\sum_{i\geq3}y_i x_i&=0.
 \end{aligned}
\]
Use degree lexicographic order with $a>b>c$ above all other letters. The leading words $ac,ab$ have no overlaps. By the diamond lemma \cite{bergman}, the words avoiding them form a basis. Give $z$ weight $2$ and every other letter weight $1$. Reductions never decrease weight, so elements of the $r$-th augmentation power involve only basis words of weight at least $r$. This proves separation in every characteristic.

Thus all finite interval products are separated by matrices, by Lemma~\ref{auggraph}. For $D^+\ne\emptyset$ or $D=\emptyset$ use Lemma~\ref{period} and restrict along the injection of Theorem~\ref{sphereembedding}.

For $D=\{0\}$ we recall why every finite matrix point factors through $B_\emptyset(F)$, as proved more generally over commutative rings in \cite{spheres}. In the image let $P,Q$ be the spans of upper and lower based loops as in Section~4. They commute. For $b\in P$ put $\Phi(b)=\sum_i x_i b y_i\in P$. As $b$ commutes with the $y_i x_j$, the sphere sums give
\[
 \Phi(b)x_j=x_j b,\qquad y_j\Phi(b)=b y_j,\qquad
 \sum_j y_j\Phi(b)x_j=b .
\]
Thus $\Phi$ maps $P$ onto $P$ by finite dimension. Since the image commutes with every $x_i y_j$, these products are central in the balanced algebra generated by $P,Q$. So are $y_i x_j$ by symmetry. For a word $W$ of displacement $-1$ this gives
\[
 x_i W x_j=\sum_l (x_i W)(x_j y_l)x_l
 =\sum_l x_j(y_l x_i)(W x_l)
 =\sum_l x_j(W x_l)(y_l x_i)=x_j W x_i .
\]
Hence we can exchange any $2$ upward labels at the same height, and likewise downward labels. Visits to a fixed height alternate in direction, so these changes together with the original matchings give all the relations of $B_\emptyset$. Apply the result already proved for this quotient.
\end{proof}

We pass to the complex $*$-algebras. A representation of the sphere on an invariant domain extends to bounded operators, since the sums of squared norms give
\[
 \sum_i\|x_i\xi\|^2=\sum_i\|x_i^*\xi\|^2=\|\xi\|^2 .
\]
We must still verify that bounded representations separate the presented algebra, and decide when we can take finite dimensional ones.

\begin{samepage}
\begin{thm}\label{starfinal}
For $N\geq2$ and all $D$ we have
\[
 (I_D)_u=(I_D)_b=I_D,\qquad
 (I_D)_{\rm mat}=
 \begin{cases}
 I_D & (D\ne\{0\}),\\
 I_\emptyset & (D=\{0\}).
 \end{cases}
\]
For $N\geq3$ the exceptional inclusion $I_{\{0\}}\subset I_\emptyset$ is strict.
\end{thm}
\end{samepage}
\begin{proof}
At a free site we use the complex sphere theorem of \cite{ideals}. Matrix $*$-points of size $2d+1$ arbitrarily close to any chosen scalar sphere point separate all polynomials of degree at most $d$ modulo the sphere relations. At a commutative site even the scalar points in any open patch suffice. Indeed in real and imaginary coordinates the equation becomes the sum of $2N$ squares equal to $1$, and stereographic coordinates identify a dense open part with an open part of affine space. A polynomial vanishing on a patch pulls back to a rational function with zero numerator.

Now Lemma~\ref{graph} gives separation on finite intervals. For $D\ne\{0\}$ use Lemma~\ref{period} as before. For $D=\{0\}$ use the factorization in the last proof, followed by separation for $D=\emptyset$, to get the matrix assertion.

To obtain bounded separation even in the exceptional case, represent a finite interval detecting a chosen nonzero coefficient in Theorem~\ref{sphereembedding}. Assign the other sites a fixed scalar point, and on the bilateral direct sum indexed by $\mathbb Z$ use all translates of this representation as diagonal blocks and the bilateral shift for $t$. The site generators are contractions. The distinct powers of the shift separate the coefficients in row zero.

Finally use at a single site the $3$ matrices
\[
 a_1=1/\sqrt3,\qquad a_2=U/\sqrt3,\qquad a_3=V/\sqrt3
\]
with $U,V$ noncommuting unitaries, $b_i=a_i^*$ and other coordinates zero. The word difference $x_2 y_1 x_3-x_3 y_1 x_2$ has at this site coefficient $(UV-VU)/(3\sqrt3)$ in front of $t$. This proves strictness.
\end{proof}

The split exceptional kernel is also nonzero over every field when $N\geq3$. At a single site take $a_1=b_1=1$, $a_2=e_{11}$, $a_3=e_{12}$ and all remaining letters zero. The same coefficient is $e_{12}$. For $N=2$ the exceptional sphere kernel is zero in both settings by the $2$-coordinate identities of \cite{spheres}. In one coordinate every sphere here is just the Laurent algebra.

These conclusions concern polynomial identities. In particular we have obtained injectivity of the polynomial sphere algebra in its universal $C^*$-completion. This answers the question from \cite{curves} mentioned in the introduction. Separation of the completion by finite matrices is a different matter. For numerical Arf semigroups with $0\notin D$ and $N\geq2$, the universal $C^*$-algebra is residually finite dimensional precisely when $m'=1$, with $m'$ as in Section~3, see \cite{curves}. For $m'\geq2$ it contains $C^*(F_2\times F_2)$, and the negative solution of the Connes embedding problem obstructs finite dimensional approximation. Thus the second multiplicity governs both the operator algebra question and the size exponents.

We can improve the separation argument by keeping track of the sizes throughout. In particular we can avoid the finite group quotient of Lemma~\ref{graph} in the sphere problem. We first need a quantitative version of the single site calculation over a field. In the following proof, $d\geq1$ is fixed. Use $E=F$ when $\#F>2d$, and otherwise let $E$ be an extension of least degree with $\# E>2d$.

\begin{samepage}
\begin{lem}\label{qsite}
At either split sphere site over $E$, polynomials of degree at most $r$, $1\leq r\leq d$, are separated modulo the site relations by representations of size at most $2r+1$.
\end{lem}
\end{samepage}
\begin{proof}
For the commutative sphere put $x_1=1+H$, $x_j=C_j$, $y_j=D_j$ for $j\geq2$, and eliminate $y_1$. Multiplication by $(1+H)^r$ gives a polynomial of degree at most $2r$, nonzero by the localization argument. Its lowest nonzero homogeneous part is nonzero at some vector over $E$ by the cardinality assumption. Substitute the corresponding scalar multiples of the nilpotent Jordan block of size $2r+1$ for the variables. The denominator is invertible and the polynomial survives.

For the free sphere use the weighted basis in the proof of Theorem~\ref{splitfinal}. As in \cite{ideals}, the lowest terms of the $2$ relations, obtained by dropping $az,za$, have the same normal words by the same leading word calculation. Hence the lowest weight part of a nonzero normal form survives modulo these lowest relations. Its weight $l$ is at most $2r$, since reduction never increases ordinary length. Writing $a=H$, $b=C_2-H$, $c=D_2-H$ and using $C_j,D_j$ for $x_j,y_j$ with $j\geq3$, the lowest relations are exactly
\[
 z=H^2-\sum_{j\geq2}C_j D_j,\qquad
 \sum_{j\geq2}[C_j,D_j]=0 .
\]
Thus we have to detect a homogeneous element $G$ of degree $l$ in $H,C_j,D_j$ modulo one sum of commutators. The scalar case is immediate.

Use first superdiagonals in size $l+1$, putting the vector of entries $v_i$ on step $i$, $1\leq i\leq l$. Write $B$ for the alternating bilinear form given by the sum of commutators, with the $H$ coordinate in its radical. We need
\[
 B(v_i,v_{i+1})=0\quad(1\leq i<l),\qquad G(v_1,\ldots,v_l)\ne0 ,
\]
where the evaluation uses one vector per letter in order. We justify existence first over an algebraic closure. Reduce $G$ to words avoiding $C_2D_2$, a leading word without overlaps. In the commutative polynomial ring of the vectors give the $C_2,D_2$ coordinates at step $i$ respective weights $2(l-i+1),2i$, and give the others weight zero. With a monomial order comparing weight first, the leading monomials of the bilinear equations are the products of the $C_2$ coordinate at $i$ and the $D_2$ coordinate at $i+1$. They use disjoint variables, so the equations form a Gr\"obner basis. Indeed the only double reductions are on disjoint factors and can be performed in either order. The leading monomial of the multilinear polynomial from $G$ avoids all these products, as do all its powers since the products are square free. The ordinary Nullstellensatz gives the desired vectors over the algebraic closure.

Here is a descent argument that also works in characteristic $2$. Fix the positions where these vectors lie in the radical and put independent radical vectors there. On each remaining run take the first vector freely. For subsequent positions use a fresh vector $w_i$ and put
\[
 v_i=B(v_{i-1},e_i)w_i-B(v_{i-1},w_i)e_i ,
\]
where $e_i$ is a coordinate vector pairing nontrivially with the preceding vector of the chosen solution. This prescription always solves the bilinear equations. Taking the free parameters from the chosen solution recovers it up to nonzero multiples at individual positions. Thus the substituted polynomial is nonzero. Each vector is at most linear in each separate parameter, so the degree in each parameter of the evaluation is at most $l$. Since $\#E>l$, we obtain a solution over $E$.

With the resulting strictly upper triangular matrices put
\[
 U=1+H,\quad R=\sum_{j\geq2} C_j D_j,\quad
 x_1=U,\quad y_1=U^{-1}(1-R),\quad
 x_j=C_j U,\quad y_j=U^{-1}D_j\quad(j\geq2).
\]
The $2$ sphere sums hold exactly. On the first superdiagonal the weight one letters have the prescribed entries, and on the second superdiagonal $z$ has entries from $H^2-R$. This follows by expanding $U^{-1}=1-H+H^2-\ldots$. All higher weight terms vanish in this size. The superdiagonal of order $l$ therefore detects the polynomial.
\end{proof}

We now let one occurrence in a reduced sequence carry a whole matrix representation. Its initial and final states will replace the ends of an edge in the construction of Section 2.

\begin{samepage}
\begin{thm}\label{qbound}
Suppose $m=\min D^+$ exists. For fixed $D$ and $N\geq2$, the complex sphere ideal $I_D$ can be tested through degree $d$ on matrix $*$-points of size at most
\[
 O_D((d+1)^{m+1}) .
\]
The bound holds arbitrarily close to the permutation poles of any scalar sphere point. It also holds over an infinite field for the split equations. Over a finite field a further factor of $\lceil\log_{\#F}(2d+1)\rceil$ suffices for $d\geq1$.
\end{thm}
\end{samepage}
\begin{proof}
Take a nonzero Laurent coefficient in Theorem~\ref{sphereembedding}. It uses only heights in $[-d,d]$. Work over $E$ as in Lemma~\ref{qsite} in the split case, and over $\mathbb C$ with actual adjoints in the complex case. Use at each site a character $\chi$ given by the chosen pole, or by the first coordinate in the split case. As complements in Lemma~\ref{normal} use the kernels of $\chi$, filtered by ordinary polynomial degree. Choose bases adapted to these filtrations. Reduction in the graph product never increases total degree, since subtracting scalars and multiplying in a site have this property.

Select a surviving reduced sequence of maximal length $b$. If $b=0$ we can use the character at all sites. Otherwise the coefficient at this sequence is a nonzero tensor sum $f$. Choose a nonzero basis coefficient in $f$ of maximal total degree and write $r_s$ for the degrees at the successive occurrences $s$. Thus
\[
 r_s\geq1,\qquad \sum_s r_s\leq d .
\]
We claim that $f$ is detected by a product of linear functionals, one per occurrence, each given by an off-diagonal entry between a first and a last basis vector in a site representation of size $2\leq n_s\leq2r_s+2$.

Indeed through degree $r_s$ the representations of size at most $2r_s+1$ separate by Lemma~\ref{qsite} or the complex sphere theorem of \cite{ideals}, in the latter case within any prescribed distance of the pole. Adjoin a copy of $\chi$ and change basis, unitarily in the complex case. The indicated off-diagonal entries separate the complement through this degree. A matrix with every such entry zero in all bases is scalar, and the added character forces this scalar to be zero on the complement. Hence the entries span the dual of the filtered complement. Take a linear combination agreeing there with the coordinate functional of the chosen basis element. The product of these combinations detects $f$, since every term with a degree above the prescribed value somewhere has smaller degree elsewhere and is killed there. Expanding proves the claim with a single entry at each occurrence.

Order the occurrences by dependence as in Section 2, using equal heights as dependent in this reduced sequence. Replace each occurrence $s$ by a chain of $n_s-1$ elements, keeping all the original order comparisons between chains. Index a basis by the order ideals of this enlarged poset. A state is thus given by counters $j_s$ between $0$ and $n_s-1$, with $j_s>0$ requiring all predecessors full. We can vary $j_s$ freely exactly when all predecessors are full and all successors empty. With the other counters fixed this gives a block of size $n_s$.

At a given site put the chosen representation for $s$ on each such block belonging to an occurrence $s$ at this site. These blocks are disjoint, since between repeated occurrences at the same site there is an intervening dependent occurrence which would have to be both full and empty. Use the character on all remaining states. This defines a representation of each site and preserves the local norm estimates in the complex case.

For distinct commuting sites the block actions commute. Indeed $2$ occurrences at these sites cannot be related by a cover. If comparable, the intervening occurrence prevents simultaneous availability, and if incomparable, varying either counter leaves the availability of the other unchanged. More explicitly the availability test uses only immediate predecessors and successors, so a change at either site preserves the block choices at the other. On simultaneously available blocks the actions are on separate coordinates.

Take the entry from the all-zero state to the full state. A syllable changes at most one counter. Thus only terms of length $b$ can contribute, and every counter has to go from empty to full in one step. The order of these operations is a linear extension of the selected sequence, and hence represents this same reduced sequence. For a fixed list of sites the extension, if possible, is unique since occurrences at each site are ordered. The entry is therefore exactly the chosen evaluation of $f$.

Finally each residue class modulo $m$ is a chain also after enlargement, and the total number of elements is at most
\[
 \sum_s(n_s-1)\leq 2d+b\leq3d .
\]
Thus at most $(1+3d/m)^m$ states suffice. A period of size $O_D(d+1)$ in Lemma~\ref{period} suffices on $[-d,d]$ for exponents between $-d$ and $d$. In the complex case the shift is a permutation matrix and multiplication on the right by it preserves the distance estimates at the sites. For finite fields restrict scalars from $E$ to $F$ once at the end, multiplying the size by the indicated extension degree.
\end{proof}

When $0\notin D$ the complex sphere bound improves to $O_D((d+1)^{m'+1})$, with $m'$ as in Section 3. Indeed we can use scalar evaluations before adjoining the character, so every counter has just $2$ states. We are counting the ideals of a reduced syllable order and the proof of Theorem~\ref{afsecond} applies directly. In particular for $D=\{m,m+1,\ldots\}$ we obtain a quadratic bound for every $m$.

For $D=\emptyset$ the commutative sites need only scalar evaluations in the complex case. The same periodic argument thus gives a linear bound. For $D=\{0\}$ this linear bound tests the matrix vanishing ideal of the sphere, in contrast with the exponential cost in affine space.

We finish this calculation with a lower bound. Restricting the labels at one height to commute leaves a different way of producing a free algebra, by using $2$ heights at a forbidden distance. The second multiplicity counts how many such constructions can be made independently.

\begin{samepage}
\begin{thm}\label{lowercomm}
Let $N\geq2$, $0\notin D$, $D^+\ne\emptyset$ and let $m'$ be the difference of the first $2$ positive forbidden distances. Any size testing the complex sphere ideal through degree $d$ is at least
\[
 c_D\left(\frac{d}{\log(d+1)}\right)^{m'}
\]
for some $c_D>0$ and all $d\geq1$.
\end{thm}
\end{samepage}
\begin{proof}
Put $m=\min D^+$. In the site model consider the pairs of heights
\[
 (j,j+m),\qquad 0\leq j<m' .
\]
The $2$ sites in a pair are free from one another in the algebraic sense of a free product. All sites belonging to different pairs commute by the calculation in Section 3.

We can realize an individual coordinate product at any of these sites by a polynomial loop based at the vertex $m$. For the edge $j$, go down from $m$ to $j+1$, perform $y_1x_1$, and return by the same path. Give the steps on the way back the labels of the corresponding outward steps and sum over all these labels. Denote the result by $L_j$. Likewise for the edge $j+m$ go up to $j+m$, perform $x_1y_1$ and return with the same summation, giving $R_j$. All intervening heights on either trip are at positive distances less than $m$ from the chosen edge. Thus in the site model the marked product can be taken past them, and all the remaining letters disappear by the sphere sums. Here we have translated the site numbers by $m$ to place the base at $m$. Both loops have degree at most $2m$.

Each marked product generates a polynomial algebra, since its values at scalar sphere points cover $[0,1]$. By the graph product normal form and Theorem~\ref{sphereembedding} the loops $L_j,R_j$ therefore generate a free algebra in $2$ letters for each $j$, and the different algebras generate their tensor product. In particular with $P$ as in the proof of Theorem~\ref{lower} the polynomial
\[
 \prod_{j=0}^{m'-1}P(L_j,R_j)
\]
is nonzero in the sphere algebra and has degree at most $4mm'k\lceil\log_2(2k)\rceil$.

The loops are self-adjoint. In a finite matrix representation their pairs generate commuting finite dimensional $*$-algebras. On an irreducible summand for their joint action they act on separate tensor factors. Indeed each image has scalar center there, and a representation of a full matrix algebra is an amplification, so we can split off the factors successively. On a summand detecting the displayed product every factor has dimension at least $k+1$ by the standard identity. The resulting bound $(k+1)^{m'}$ gives the assertion.
\end{proof}

\section{Scalar and permutation poles}

Let $I$ be $J_D$ or $I_D$, and let $p$ be any scalar point, so $\sum_i|p_i|^2=1$ in the second case. For a matrix size $k$ use the poles
\[
 (p_1 U,\ldots,p_N U),\qquad U\in M_k(\mathbb C)\text{ a permutation matrix}.
\]
These satisfy the equations, since the factors $U,U^*$ cancel according to the final displacement. Write $I(p,{\rm perm})$ for the polynomials vanishing on matrix solutions within some fixed positive distance of these poles in all sizes. As in Section~8 use the maximum of the coordinate norms. Write $I(p)$ for the analogous ideal using only $U=1$.

\begin{samepage}
\begin{thm}\label{poles}
At the affine origin $J_D(0)=J_D$ for every $D$. At every nonzero scalar point we have
\[
 \begin{array}{c|cc}
 &D\ne\{0\}&D=\{0\}\\ \noalign{\vskip2pt}\hline\noalign{\vskip2pt}
 J_D(p,{\rm perm})&J_D&J_\emptyset\\
 I_D(p,{\rm perm})&I_D&I_\emptyset
 \end{array}
\]
where the sphere row applies to $\|p\|=1$.
\end{thm}
\end{samepage}
\begin{proof}
At the origin use Theorem~\ref{afmatrix}. For $D\ne\{0\}$ we apply Proposition~\ref{affembed} or Theorem~\ref{sphereembedding}. At a polynomial site the finite matrix points arbitrarily close to $p$ separate the site algebra. In the commutative case this follows by evaluating polynomials on open sets. In the free case a matrix entry vanishing on a neighborhood vanishes everywhere in that size by polynomiality in the real and imaginary parts. All sizes together separate by Theorem~\ref{afmatrix} with $D=\mathbb N_0$. For a sphere site we have already recorded the local assertion in the proof of Theorem~\ref{starfinal}.

Choose vertex representations injective on the required finite spans, using only matrices within $\varepsilon$ of $p$. As in the proof of Theorem~\ref{transfer}, Lemma~\ref{graph} preserves these bounds and Lemma~\ref{period} gives a permutation $U$ with
\[
 \|x_i-p_iU\|<\varepsilon .
\]
This proves the first column. In the exceptional sphere case use Theorem~\ref{starfinal} and the result for $D=\emptyset$. In the exceptional affine case choose $j$ with $p_j\ne0$. At distance less than $|p_j|$ the coordinate $x_j$ is invertible, so Theorem~\ref{afchain} forces the relations for $D=\emptyset$. This gives the other entry as well.
\end{proof}

To understand the result of fixing $U=1$, let $C_{\rm aff}$ be the ideal generated by all commutators of the $2N$ letters and put $C_{\rm sph}=C_{\rm aff}+(\sum_i x_i y_i-1)$. These are the classical vanishing ideals.

\begin{samepage}
\begin{thm}\label{scalar}
For $p\ne0$ the ordinary scalar tests give
\[
 \begin{array}{c|cc}
 &1\in D&1\notin D\\ \noalign{\vskip2pt}\hline\noalign{\vskip2pt}
 J_D(p)&J_D&C_{\rm aff}\\
 I_D(p)&I_D&C_{\rm sph}
 \end{array}
\]
again with the sphere row restricted to scalar sphere points.
\end{thm}
\end{samepage}
\begin{proof}
If $1\in D$, additivity gives $D=\mathbb N$ or $\mathbb N_0$. In the periodic construction of Theorem~\ref{poles}, keep the matrices $a_i=x_i U^*$ fixed and replace $U$ by an arbitrary unitary $V$ of the same size, setting $x_i=a_i V$. There are no relations between distinct sites. In the alternating case the $a_i,a_i^*$ commute, so all alternating exchanges hold. In the sphere case the $2$ sums are preserved. For a polynomial vanishing near the scalar pole take the $a_i$ sufficiently close to $p_i1$. Its matrix entries then vanish for $V$ near $1$, and hence at $U$, by analyticity along a path $V=\exp(isH)$ with $\exp(iH)=U$, $H=H^*$. This gives the first column.

Suppose $1\notin D$. Choose $j$ with $p_j\ne0$ and multiply this coordinate by a fixed phase to make $p_j>0$. Near the scalar point the polar unitary
\[
 U=x_j(x_j^*x_j)^{-1/2}
\]
is an alternating polynomial on each matrix point by interpolation on the finite spectrum. Also $\|U-1\|<1/2$ in a neighborhood uniform in the size. Indeed if $\|x_j-p_j1\|<\delta<p_j$ then the singular values lie in $[p_j-\delta,p_j+\delta]$, so $\|U-1\|\leq2\delta/p_j$.

Set $a_i=x_iU^*$ and let $C$ be the $*$-algebra generated by the $a_i$. Since $a_iU=x_i$ and $a_i^*U=U y_i U$ are alternating substitutions, the marked crossing at distance one gives
\[
 [C,U C U^*]=0 .
\]
For every projection $P\in C$ the $2$ projections $P,U P U^*$ commute and their distance is at most $2\|U-1\|<1$. They are equal, since distinct commuting projections have distance $1$. Thus $U$ commutes with $C$ by spectral decomposition. It follows that $C$ is commutative and the $x_i=a_iU$ are commuting normal matrices.

This gives the inclusion of the classical ideal in the local ideal. For the reverse inclusion it suffices to use scalar points in an open patch, as in the proof of Theorem~\ref{starfinal}.
\end{proof}

For instance take $D=\{2,3,\ldots\}$. Every matrix point sufficiently near any nonzero scalar point consists of commuting normal matrices. Nevertheless the affine ideal can be tested at the origin with a size bound linear in the degree, and both the affine ideal and the sphere ideal can be tested near the permutation poles of that same point. With $D=\{0\}$ even the permutation poles miss the alternating triple of Section~4. It is the origin that recovers the order at a single edge.

The size question now takes a more precise form. For $0\in D$ with a first positive forbidden distance $m$, Theorems~\ref{afmatrix} and \ref{lower} give the affine exponent $m$, up to logarithmic factors. Can we remove the logarithm in the lower bound? When $0\notin D$, is the second multiplicity the optimal exponent? For convenience let $H_D(d)$ denote the least size testing the sphere ideal through degree $d$ on complex matrices, allowing all sizes up to the bound. Here is a summary for $m=\min D^+$ finite, in the range $N\geq3$. Write $l=d/\log(d+1)$ and suppress constant factors depending on $D$ in the bounds.
\[
 \begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{K_D(d)\ \text{affine}}&
   \multicolumn{2}{c}{H_D(d)\ \text{sphere}}\\
 &\text{lower}&\text{upper}&\text{lower}&\text{upper}\\ \noalign{\vskip2pt}\hline\noalign{\vskip2pt}
 0\in D&l^m&d^m&l^m&d^{m+1}\\
 0\notin D&l&d^{m'}&l^{m'}&d^{m'+1}
 \end{array}
\]
The elementary affine lower bound in the last row follows by substituting the words in $x_1,x_2$ alone into the standard identity as in Theorem~\ref{lower}. In fact no $2$ different upward words can be matched, since each step has its own height. Thus the same identity gives a nonzero polynomial in every affine algebra. The loops of Theorem~\ref{lowercomm} give nothing more in affine space, since without the sphere sums the letters passed on the way do not cancel. For $j<j'$ the loop $R_{j'}$ passes through the height $j+m$, at the forbidden distance $m$ from the marked product of $L_j$. Thus these loops no longer commute.

For the spheres, the passage from one Laurent coefficient to a periodic model costs one power of the degree. This can be avoided for the free complex sphere by the local theorem of \cite{ideals}. It would be interesting to know how far this improvement extends. As for the logarithms, in Theorem~\ref{lower} they come only from the length of the words substituted into the standard polynomial, and polynomial identities of $M_k(\mathbb C)$ in $2$ variables of degree $O(k)$ would remove them.

Finally, the exact sizes of Theorem~\ref{extreme} depend on the number of coordinates. The program \texttt{extremes.py} computes $K_\emptyset(d)$ exactly in low degrees, using the description of the points in the proof of Theorem~\ref{extreme}. For $N=2$ it finds the values $1,2,3,3,4,5,6,7,8$ through degree $9$, and for $N=3$ it finds $K_\emptyset(d)=d$ through degree $7$. Is $K_\emptyset(d)=d-1$ for $N=2$ and all $d\geq4$, and is $K_\emptyset(d)=d$ for $N=3$ and all $d$? Here the lower bound $d-1$ needs walks spanning $d-1$ edges, and the upper bound needs to exclude nonzero combinations of straight words of length $d$ in $2$ letters whose label lists in the residue classes modulo $n$ cancel, for every $n<d$.

\end{document}